\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,graphicx}
\usepackage[letterpaper,margin=1.15in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{microtype,booktabs}
\usepackage[svgnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=DarkSlateGray,urlcolor=MidnightBlue,
  pdfauthor={Jianuo Xu},pdftitle={Moving cylinders and partial regularity for supercritical dissipative SQG}]{hyperref}
\usepackage{bookmark}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\eps}{\varepsilon}

\newcommand{\D}{\mathcal D}

\newcommand{\code}[1]{\texttt{\small #1}}
\DeclareMathOperator{\supp}{supp}

\allowdisplaybreaks[2]
\newcommand{\fint}{\mathchoice%
{\mkern2mu\rlap{\scalebox{1.05}{$-$}}\!\int}%
{\mkern2mu\rlap{\scalebox{.97}{$-$}}\!\int}%
{\rlap{\scriptsize$-$}\int}{\rlap{\tiny$-$}\int}}
\newcommand{\xx}{\mathbb X}
\newcommand{\HH}{\mathcal H}
\newcommand{\RR}{\mathcal R}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\B}{\mathcal B}

\newcommand{\esssup}{\operatorname*{ess\,sup}}
\title[Moving cylinders for supercritical SQG]{Moving cylinders and partial regularity\\ for supercritical dissipative SQG}
\author{Jianuo Xu}
\date{26 December 2026}
\thanks{\copyright\ 2026 Jianuo Xu. Distributed under the Creative Commons Attribution 4.0 International License.}
\begin{document}
\begin{abstract}
We consider the unforced surface quasi-geostrophic equation with
dissipation $\nu(-\Delta)^{\beta/2}$ on the plane or the square torus.
For $2/3\le\beta<1$ we bound the local upper box dimension of the
space-time singular set of bounded suitable solutions by $5-3\beta$
and prove that its Hausdorff measure at that exponent vanishes.
Both statements use the ordinary Euclidean metric. Almost every
spatial section has locally zero upper Minkowski content in
dimension $4-3\beta$. An independent Lean~4 proof establishes
these statements for a real-space formulation with one translated
entropy power.
The method follows scalar oscillations in cylinders transported by
averaged velocities. A small local pair energy reduces the oscillation
even when the rescaled diffusivity is very small. Iterating this estimate
reaches a cylinder where dissipation controls the drift.
We also prove a test at a single earlier time and a lower bound on
the gradient in shrinking balls about any first singular point.
There is no smallness condition on the solution in the ambient energy class.
\end{abstract}
\maketitle
\section{Introduction}

\subsection{The question}
Let $\xx$ be the plane or the flat square torus of period $2\pi$.
Write $J(x_1,x_2)=(-x_2,x_1)$. We study the real unforced equation
\begin{equation}\label{eq:sqg}
 \partial_t\theta+\divg(u\theta)+\nu\Lambda^\beta\theta=0,\qquad
 u=\RR\theta=J\nabla\Lambda^{-1}\theta,\qquad
 \Lambda=(-\Delta)^{1/2},
\end{equation}
with $\nu>0$ and $0<\beta<1$. The velocity operator has order
zero and is divergence free. A scalar oscillation of size $A$
at length $r$ induces a transport rate of order $A/r$, whereas
the dissipative rate is $\nu r^{-\beta}$. Equating the two
suggests the critical spatial exponent $a=1-\beta$.
On the plane the fixed-coefficient scaling is
$\theta_\lambda(t,x)=\lambda^{\beta-1}
\theta(\lambda^\beta t,\lambda x)$. Local changes of scale on
a periodic lift change the period. No dilation by a nonintegral
factor is used as a self-map of a fixed torus.

At the critical exponent $\beta=1$, Kiselev, Nazarov and Volberg
\cite{KNV} used preserved moduli of continuity and Caffarelli
and Vasseur~\cite{CV} used local energy estimates and oscillation
reduction. A logarithmically supercritical regime is accessible
to the modulus method~\cite{DKV}. For a fixed power $\beta<1$
the maximum principle alone bounds $A$ independently of $r$,
while the amplitude suggested by the balance tends to zero.
There are global results for special large data, for example
\cite{ZL}, and a sufficient regularity criterion above the
critical H\"older exponent~\cite{CW}. Here we ask how large the
set can be where this local criterion fails for energy solutions
with no smallness condition on the datum.

\subsection{Main results}
We consider solutions bounded on interior time slabs, with finite
energy there and local entropy inequalities for the powers of
every constant translate of the scalar. Definition~\ref{def:suitable}
states the assumptions explicitly. Proposition~\ref{prop:exist}
constructs such solutions from arbitrary $L^2$ data on either
domain. Write $\Sigma$ for the complement of the open set on
which $\theta$ is locally uniformly H\"older in space with
exponent strictly above $1-\beta$. Proposition~\ref{prop:classical}
shows that this is precisely the failure set for local classical
regularity. We use the ordinary Euclidean metric in space-time,
with the local quotient metric on the torus.

\begin{thm}\label{thm:main}
Suppose $2/3\le\beta<1$ and let $\theta$ be a bounded suitable
solution of \eqref{eq:sqg}. Set $d=5-3\beta$. Then
\[
       \HH^d(\Sigma)=0,\qquad
       \overline{\dim}_{\rm box}(\Sigma\cap K)\le d
\]
for every compact interior space-time set $K$. For almost every
time $t$ the spatial section $\Sigma_t$ has zero upper Minkowski
content at dimension $4-3\beta$, locally in space.
\end{thm}

For a bounded set in ambient dimension $n$, zero upper Minkowski
content at dimension $s$ means that the volume of its open
$r$-neighborhood is $o(r^{n-s})$. Upper box dimension is the
limit superior of $\log N_r/\log(1/r)$ with $N_r$ the least
number of radius-$r$ balls covering the set, taking dimension
zero for the empty set. The full space-time neighborhood estimate
\eqref{eq:volume} has a logarithmic loss. We obtain exact
$d$-dimensional Hausdorff measure zero by separately controlling
the speed of averaged trajectories.
For $\beta>2/3$, Theorem~\ref{thm:gauge} proves the stronger
zero-measure statement for the gauge
\[
                r^d\log(1/r)\log(e\log(1/r)) .
\]
At $\beta=2/3$ the assertion is zero three-dimensional measure.
For $\beta=3/4$ the space-time bound is $11/4$ and the almost
everywhere spatial bound is $7/4$. The estimates allow singular
points and exceptional times. In particular they give neither a
finite-time singular solution nor global classical regularity for
arbitrary smooth data.

Theorem~\ref{thm:lift} proves the same dimension bounds using a
single translated entropy power $4/(2-\beta)$, a local integral
bound on the dissipation and a velocity defined by subtracting a
far kernel. It also bounds the exceptional times for spatial
sections. Its Lean~4 proof works directly with moving tests and
spatial finite differences. Section~\ref{sec:lifts} identifies
the solutions of Definition~\ref{def:suitable} with members of this
larger class, including the periodic case.

Related work on the torus~\cite[Theorems~1.1 and~1.2]{XuTS}
gives lower bounds on the Fourier spectrum at a possible first
loss of smoothness. These bounds concern the entire spatial
domain at the endpoint of a classical trajectory. The present
argument localizes the dissipation along moving paths and
counts bad neighborhoods throughout the time interval of a
suitable solution. It applies even when no classical interval
preceding the point under consideration is specified.

\begin{cor}\label{cor:compact}
For $2/3\le\beta<1$ and the global solutions of
Proposition~\ref{prop:exist},
$\Sigma\cap\{t\ge t_0\}$ is compact for every $t_0>0$ and obeys
the upper box bound of Theorem~\ref{thm:main}.
\end{cor}
\begin{proof}
The proof of \eqref{eq:volume} only needs the scalar and $L^2$
bounds and the integral of the homogeneous dissipation on an
enlarged time slab. These are finite on $[t_0/2,\infty)$ by
Proposition~\ref{prop:exist} and its positive-time bound.
Thus one can apply that estimate to the entire indicated set
with a margin at the lower endpoint. A neighborhood of fixed
positive radius has finite volume, which excludes an unbounded
sequence of separated points. The set is closed.
\end{proof}

\subsection{Relation to previous dimension estimates}
Colombo and Haffter developed the moving-frame method for this
problem. They use $(-\Delta)^\alpha$, so $\beta=2\alpha$.
On the plane their first result
\cite[Theorem 1.1 and Remark 1.2]{CH1} gave the Hausdorff
bound $d_1=2/\beta^2+1/\beta-1$ and the same upper box bound
away from the initial time, for $\beta>(1+\sqrt{33})/8$.
They subsequently proved the Hausdorff bound $d_2=2/\beta^2$
for $\beta>\sqrt{2/3}$ and raised the question of improving the
box estimate~\cite[Theorem 1.1 and Section 1]{CH2}.
On the common range,
\[
        d_1-d_2=\frac{1-\beta}{\beta},\qquad
        d_2-d=\frac{(1-\beta)(2+2\beta-3\beta^2)}{\beta^2}>0 .
\]
The number $d$ is also strictly less than $4/\beta-2$, the
Euclidean dimension proposed in \cite[Section 1.3, (8)]{CH1}.
The prescribed anisotropic covers in (7) of that paper pose a
different question. Our covers are Euclidean.

Throughout this comparison we use failure of the spatial
H\"older criterion, with the characterization in \cite[Section 3.4]{CH2}. The local conclusion in Section~\ref{sec:regular} specifies the time
derivatives obtained here. We give the reduction from their
extension inequality to the boundary pairing in
Section~\ref{sec:entropy}. Boundedness on positive-time slabs
is explicit here. The role of the level-set inequalities in
deducing boundedness from weak solution hypotheses is discussed
in \cite[Remark 3.4]{CH2}. We do not deduce it from the global
quadratic energy inequality alone.

\subsection{The mechanisms in the proof}
The one-scale test of Proposition~\ref{prop:chart} removes both
the averaged velocity and the scalar mean at each time. With
the latter choice the far dissipative kernel is replaced by a
difference with one more power of spatial decay. In a sequence
of small tests the limit solves a linear heat equation modulo
constants. Subtracting that solution in a second localized entropy
inequality gives strong convergence up to the observation time,
even at the borderline transport exponent $q=2/\beta$.

A summable version of the tail test also yields a localized bound
at a possible first singularity. Theorem~\ref{thm:first} shows that
each fixed left singular point requires a gradient at least
$c/(\tau\log(e/\tau))$ in a ball of radius $C\tau\log(e/\tau)$
at every sufficiently small time $\tau$ before the endpoint.
This conclusion concerns the original smooth evolution and holds
for every $0<\beta<1$.

Theorem~\ref{thm:slice} turns this criterion into an estimate at a
single earlier time for all $0<\beta<1$. The test uses a family
of nested balls about one point on the averaged flow. After
rescaling by $r$, the permitted unnormalized $L^q$ size grows
linearly with the radius, with a further allowance at large
radii. All these balls follow the same fine-scale path. The
transport error in the local entropy can then be absorbed after
taking a supremum of time-integrated pair energies. At
$q=4/(2-\beta)$, Sobolev--Poincar\'e reduces failure of this
test to a spatial maximal function estimate with threshold
comparable to $r^{-(3\beta-2)}$. Integration over the anchors
by preservation of area gives the volume bound in
Section~\ref{sec:dimension}.

For the refinement in Section~\ref{sec:intrinsic} we change
both the time length and the averaging scale. The length is a
fixed small multiple of the spatial radius divided by the
current amplitude bound. In these variables diffusion is weak at
the first scales. The two cutoffs in Lemma~\ref{lem:osc} give a
uniform oscillation reduction from local energy despite that
degeneracy. The first failed test pays for a cover by moving
tubes. A small decrease in the derivative order makes the costs
summable over the initial scales. We use standard fractional
Sobolev and compactness results as in \cite{DPV,Simon}.

\section{Solutions and localized entropies}\label{sec:entropy}

Set $\xx=\R^2$ or $\xx=\T^2=(\R/2\pi\Z)^2$, with ordinary
Lebesgue measure per cell in the latter case. We use angular
frequencies and $\Lambda^s$ with symbol $|\xi|^s$, and take the
zero mode of $\RR=J\nabla\Lambda^{-1}$ to be zero.
For $h,k\in H^{\beta/2}$ the pairing is
\begin{equation}\label{eq:bilinear}
 \langle\Lambda^\beta h,k\rangle=
 \frac{c_\beta}{2}\int_\xx\int_{\R^2}
 \frac{(h(x+z)-h(x))(k(x+z)-k(x))}{|z|^{2+\beta}}\dd z\dd x,
\end{equation}
where $c_\beta^{-1}=\int_{\R^2}(1-\cos z_1)|z|^{-2-\beta}\dd z$.
This follows by Plancherel and rotation and dilation in the
$z$ integral. For a compact plane test of a periodic distribution,
periodize the test to apply the identity. One can unfold the
result since the local pairing is integrable by Cauchy--Schwarz
and the distant kernel is integrable.

\begin{defn}\label{def:suitable}
A bounded suitable solution on an open interval $I$ is a real
distributional solution of \eqref{eq:sqg} with, on each compact
subinterval,
\begin{equation}\label{eq:class}
 \theta\in L^\infty_{t,x}\cap L^\infty_t L^2_x\cap
                              L^2_t H^{\beta/2}_x ,
\end{equation}
such that for every constant $m\in\R$ and $p\ge2$, with
$F_p(z)=|z|^p$,
\begin{equation}\label{eq:entropy}
 \partial_t F_p(\theta-m)+\divg(uF_p(\theta-m))
      +\nu F'_p(\theta-m)\Lambda^\beta\theta\le0 .
\end{equation}
The final term against a nonnegative smooth compactly supported
test $\psi$ uses the integral in time of \eqref{eq:bilinear} with
$k=\psi F'_p(\theta-m)$. This is well defined since $F'_p$ is
Lipschitz on bounded sets. We call a point regular if in some
open neighborhood the scalar admits a representative locally
uniformly $C^\gamma$ in space for some $\gamma>1-\beta$,
$\gamma<1$. Write $\Sigma$ for the complement of the regular set.
\end{defn}

The equation and \eqref{eq:class} give a locally Lipschitz path
into $H^{-1}$, since $u\theta$ is bounded in $L^2_x$ uniformly
on each slab. The uniform $L^2$ bound gives a weakly continuous
$L^2$ representative by density. The scalar bound persists at
each time by lower semicontinuity, giving weak continuity into
every local finite $L^p$, $1<p<\infty$. All conclusions below
use this representative. Section~\ref{sec:regular} identifies
the regular set with local classical regularity.

\subsection{Relation to the extension inequality}
Let $U$ denote the weighted harmonic extension of $\theta$,
$w(y)=y^{1-\beta}$, $\Delta_w=w^{-1}\divg(w\nabla)$ in the
extended space, and let $c$ be the extension constant for which
$-cw\partial_y U\to\Lambda^\beta\theta$ at the boundary
\cite{CS,CH2}. For a smooth compactly supported extension test
$\Phi$ with $\partial_y\Phi=0$ at $y=0$, set $\psi=\Phi|_{y=0}$,
$V=U-m$. The following identity is integrated over time as well
as the indicated spaces,
\begin{align}
 \int\langle\Lambda^\beta\theta,\psi F'_p(\theta-m)\rangle\dd t
  &=
 \frac{4(p-1)}p c\iiint w\Phi\,|\nabla |V|^{p/2}|^2
        -c\iiint w |V|^p\Delta_w\Phi .\label{eq:extension}
\end{align}
Indeed the boundary pairing equals
$c\iiint w\nabla U\cdot\nabla(\Phi F'_p(V))$. The chain rule
and integration by parts give \eqref{eq:extension}, since the
weighted normal derivative of the test vanishes at zero.
To justify the identity, mollify the scalar in space. The
extensions converge strongly in the weighted gradient norm by
the extension energy identity and in weighted $L^2$ on finite
height strips by contraction of the Poisson averages. They are
uniformly bounded. Almost everywhere convergence on a subsequence
and continuity of $F_p''$ give strong convergence of the
localized tests in the weighted energy space and hence of their
traces in $L^2_t H^{\beta/2}_x$. For $p=2$ use the Sobolev chain
rule for the absolute value.

Taking a test flat in $y$ near zero with prescribed boundary
value shows that \cite[Definition 3.5, (24)]{CH2} implies
\eqref{eq:entropy} under \eqref{eq:class}. One takes the terminal
time after the temporal support. Conversely, integrating up to
Lebesgue times by smooth approximation recovers the local extension
inequality from \eqref{eq:entropy} for such solutions. A positive
divisor in the affine change of scalar simply scales the inequality
by a constant. In this comparison $\nu=1$.

\subsection{Moving references}
For a smooth scalar $m=m(t,x)$ the left side of
\eqref{eq:entropy} acquires the additional term
\begin{equation}\label{eq:shift}
           F'_p(\theta-m)(\partial_t m+u\cdot\nabla m).
\end{equation}
To prove this, test the constant-$b$ inequalities against
$\psi(t,x)\rho_\epsilon(b-m(t,x))$ and integrate in $b$,
where $\rho_\epsilon$ is a nonnegative smooth approximate identity.
Integrate the derivatives of $\rho_\epsilon$ by parts in $b$.
The paired tests converge in $L^2_t H^{\beta/2}_x$ by dominated
convergence of the squared difference quotients. Indeed on the
support the differences are bounded by a fixed multiple of the
differences of $\theta$, $m$ and the cutoff.
This argument also allows the sum of a smooth local reference
and a Lipschitz function of time by time mollification, with
uniform derivative bound and almost everywhere convergence of
derivatives. Translating tests by a Lipschitz path, justified by
the same approximation, subtracts its velocity from the drift.
The diffusion pairing is unchanged by translation.

\subsection{Existence in the stated class}
The class contains global weak continuations. We give details
for both domains, including the compactness at spatial infinity.

\begin{prop}\label{prop:exist}
For $0<\beta<1$, $\nu>0$, and each real $L^2$ initial datum on
$\xx$, there exists a bounded suitable solution on $(0,\infty)$
with this strong $L^2$ initial trace. It satisfies
\begin{equation}\label{eq:energy}
 \frac12\|\theta(t)\|_2^2+
       \nu\int_s^t\|\Lambda^{\beta/2}\theta\|_2^2\dd\tau
          \le\frac12\|\theta(s)\|_2^2
\end{equation}
for $s=0$ and almost every $s>0$, and every $t\ge s$.
It coincides with a classical solution from the same datum as
long as the latter has bounded Sobolev norms of every order on
compact time intervals starting at zero.
\end{prop}

\begin{proof}
Approximate the initial datum in $L^2$ by smooth data in all
Sobolev spaces. Replace the advecting velocity only by
$u_\epsilon=\phi_\epsilon*\RR\theta_\epsilon$, using a smooth
even probability kernel of width $\epsilon$. For each fixed
$\epsilon$ this gives global smooth solutions. Here are details.
For a given smooth divergence-free drift with bounded spatial
derivatives, project the scalar equation and datum onto frequencies
$|\xi|\le N$. This gives a bounded linear evolution on the projected
$L^2$ space. The orthogonal projection commutes with derivatives.
Testing up through order $m$ gives $L^2$ contraction and the
$H^m$ estimate by Gronwall with coefficient
$C_m\|u_\epsilon\|_{W^{m,\infty}}$.
Time derivatives are bounded in $H^{m-1}$ for $m\ge1$. Local
compactness, weak lower semicontinuity and testing against
projected smooth functions give the linear solution as $N\to\infty$.
Uniqueness follows by the $L^2$ estimate. Iterate these linear
equations starting with the smooth datum as a constant path and
using the preceding iterate in the drift. Every drift derivative
is bounded by a constant depending on its order and $\epsilon$
times the initial $L^2$ bound. Thus on finite intervals each
Sobolev norm stays bounded uniformly in the iteration. For
successive differences the $L^2$ norm is bounded by a fixed
multiple of the time integral of the preceding difference norm,
using the gradient bound and the $L^2$ velocity estimate.
Factorial convergence and interpolation give the asserted
solution, with equality in \eqref{eq:energy}.

For $p\ge2$, Cauchy--Schwarz on each segment in
\eqref{eq:bilinear} gives
\[
 \frac{\dd}{\dd t}\|\theta_\epsilon\|_p^p+
    \frac{4\nu(p-1)}p
       \|\Lambda^{\beta/2}|\theta_\epsilon|^{p/2}\|_2^2\le0 .
\]
The integrations on the plane follow by exhaustion since the
smoothed velocity is bounded. By fractional Sobolev and monotonicity,
with $\chi=2/(2-\beta)$,
\[
 (t-s)\|\theta_\epsilon(t)\|_{p\chi}^p
     \le C_\beta(\nu^{-1}+t-s)\|\theta_\epsilon(s)\|_p^p .
\]
Apply this on successive intervals with endpoints $t(1-2^{-j})$
and powers $2\chi^j$. The sum of inverse powers is $1/\beta$,
so
\[
  \|\theta_\epsilon(t)\|_\infty
    \le C_\beta(1+(\nu t)^{-1})^{1/\beta}\|\theta_\epsilon(0)\|_2 .
\]

Uniformly up to zero we have the energy bounds and a bound for
$\partial_t\theta_\epsilon$ in $L^\infty_t H^{-4}_x$ from
$\|u_\epsilon\theta_\epsilon\|_1\le\|\theta_\epsilon\|_2^2$.
Thus a subsequence converges weakly in $L^2$ at every time by
equicontinuity against a dense family, and strongly in local
space-time $L^2$ by compactness~\cite{Simon}. Its initial trace
is strong. More precisely
\[
 \lim_{\tau\downarrow0}\limsup_{\epsilon\downarrow0}\,
   \sup_{0\le s\le\tau}\|\theta_\epsilon(s)-\theta(0)\|_2=0
\]
by expanding the square, using energy contraction and testing
the time derivative against a fixed $H^4$ approximation of
$\theta(0)$.

For global compactness on the plane, let $\eta_R$ vanish on
$B_R$ and equal one off $B_{2R}$, by dilation of a fixed smooth
cutoff with values in $[0,1]$. The quadratic convexity inequality
$\Lambda^\beta(\theta_\epsilon^2)\le
2\theta_\epsilon\Lambda^\beta\theta_\epsilon$ gives, on
$0<\tau\le t\le T$,
\[
 \int\eta_R\theta_\epsilon(t)^2
 \le \int\eta_R\theta_\epsilon(\tau)^2+
       C_{\tau,T}(R^{-1}+R^{-\beta}).
\]
Use $\|\nabla\eta_R\|_\infty\le C/R$,
$\|\Lambda^\beta\eta_R\|_\infty\le C R^{-\beta}$ and the
positive-time scalar bound in the transport term. A second cutoff
tending to one justifies this noncompact test. Choose $\tau$ small
first, then $R$ large. This gives tightness and hence strong
space-time $L^2$ convergence on finite intervals and, on a further
subsequence, strong $L^2_x$ convergence at almost every time.
Consequently \eqref{eq:energy} follows by lower semicontinuity.

The velocities converge strongly in space-time $L^2$, giving
the weak equation. For any convex $G\in C^2(\R)$ and nonnegative
compact test $\psi$ in positive time the diffusion pairing at a
fixed time, with scalar $h$, is
\begin{align*}
 \langle\Lambda^\beta h,\psi G'(h)\rangle
 &=\int_\xx G(h)\Lambda^\beta\psi\\
 &\quad+c_\beta\int_\xx\int_{\R^2}\psi(x)
   \frac{G(h(x+z))-G(h(x))-G'(h(x))(h(x+z)-h(x))}
        {|z|^{2+\beta}}\dd z\dd x .
\end{align*}
Delete a neighborhood of the diagonal and then use the quadratic
remainder bound and \eqref{eq:bilinear} to see this identity.
The second term passes to a lower bound by Fatou, the first
converges by dominated convergence on the time support since
$\Lambda^\beta\psi$ is integrable. The other terms pass by
the scalar bound and strong local convergence. Thus the limit
satisfies \eqref{eq:entropy}, in fact for every such convex $G$.

Finally, test the weak equation against a smooth comparison
solution $\Theta$, by approximation with compact tests.
Combining with \eqref{eq:energy} and the smooth energy equality
gives for $w=\theta-\Theta$
\[
 \tfrac12\|w(t)\|_2^2+\nu\int_0^t\|\Lambda^{\beta/2}w\|_2^2
    \le-\int_0^t\int_\xx w\,\RR w\cdot\nabla\Theta .
\]
The transport pairing is integrable up to zero using the bounded
gradient and both $L^2$ bounds. Gronwall gives coincidence.
\end{proof}

\section{A moving regularity criterion}\label{sec:chart}

We take $\nu=1$ throughout the proof. Indeed,
$\nu^{-1}\theta(t/\nu,x)$ has coefficient one. Returning to the
original variables multiplies amplitudes by $\nu$ and divides time
lengths by $\nu$. The time dilation is bi-Lipschitz for each fixed
$\nu>0$. Put $a=1-\beta$.

Fix a radial nonnegative $\phi\in C_c^\infty(B_1)$ with integral one.
Write $\bar h_R(t,x)=(\phi_R*h)(t,x)$, where
$\phi_R(y)=R^{-2}\phi(y/R)$. At a point $(t_*,x_*)$ set
\begin{equation}\label{eq:center}
 \dot X_r(t)=\bar u_r(t,X_r(t)),\qquad X_r(t_*)=x_*,
 \qquad I_r=(t_*-r^\beta,t_*+r^\beta).
\end{equation}
We take $\overline{I_r}$ in the solution interval. The path exists
uniquely, since the averaged vector field and its spatial derivatives
are bounded by the slab $L^\infty_t L^2_x$ norm times constants
depending on $r$. The maps in the terminal spatial variable preserve
area by the Jacobian equation. For a backward test replace $I_r$ by
$(t_*-r^\beta,t_*)$, allowing the right endpoint of a slab with the
stated uniform bounds.

For $q\ge 2/\beta$ finite and $a<\gamma<\sigma<1$, define
\begin{align}
 \mathcal X(f)&=\sup_{R\ge1}R^{-\sigma}
            \left(\fint_{B_R}|f|^q\right)^{1/q},\label{eq:spacex}\\
 \mathcal P_q(f;B)&=\iint_{B^2}
                \frac{|f(y)-f(z)|^q}{|y-z|^{2+\beta}}\dd y\dd z .
\end{align}
Throughout, averages and differences in the periodic setting use the
plane lift. In the variables $t=t_*+r^\beta s$ put
\[
 F(s,y)=r^{-a}\{\theta(t,X_r(t)+r y)-\bar\theta_r(t,X_r(t))\}.
\]
Writing $I=(-1,1)$ or $I=(-1,0)$ respectively, define
\begin{equation}\label{eq:chartenergy}
 E_r=\esssup_{s\in I}\mathcal X(F(s))
             +\left(\int_I\mathcal P_q(F(s);B_{16})\dd s\right)^{1/q}.
\end{equation}

\begin{prop}\label{prop:chart}
There are constants $e_*,c_*>0$ and $C$ depending only on
$\beta,q,\gamma,\sigma,\phi$ such that $E_r\le e_*$ implies
\[
 \esssup_{\substack{t\in I_r\\|t-t_*|<c_*r^\beta}}
 [\theta(t)]_{C^\gamma(B_{c_*r}(X_r(t)))}\le C E_r r^{a-\gamma}.
\]
In particular the symmetric test yields an open regular tube.
\end{prop}

\subsection{Velocity differences}
When $\int\phi f=0$ the Riesz transform taken modulo constants obeys
\begin{equation}\label{eq:rx}
 \mathcal X(\RR f-\overline{\RR f}_1(0))\le C\mathcal X(f).
\end{equation}
On $B_R$, $R\ge1$, use the $L^q$ estimate on the part in $B_{4R}$.
The variation of the exterior transform across $B_R$ costs
$C\sum_{j\ge1}2^{-j}(2^jR)^\sigma\mathcal X(f)$ by the difference
of kernels. This proves the bound relative to the average at $R$.
Telescope the averages from $1$ to $R$ using dyadic ratios and
$\sigma>0$. The estimate also holds with any $1<q<\infty$,
$0<\sigma<1$. For periodic lifts the kernel differences represent
the periodic transform modulo constants. For instance, write
$\Lambda^{-1}$ on nonzero modes as the integral of
$(\pi t)^{-1/2}e^{t\Delta}$ over positive $t$. Periodization of
the heat kernel gives the assertion for polynomials. For the
differenced far kernel the integrated gradient difference is bounded
by $C R|z|^{-3}$ for $|z|>4R$. Periodic smooth approximation and
the local $L^q$ bound then give the identity for bounded fields.

\subsection{Compactness and the limiting heat flow}
Put $e=E_r\le1$. If $e=0$, the scalar is spatially constant on the
time interval. Otherwise divide $F$ and the corresponding velocity
difference by $e$, obtaining $f$ and $v$ with zero $\phi$-averages.
Equations \eqref{eq:center} and \eqref{eq:rx} give
\begin{align}
 &\esssup_{s\in I}(\mathcal X(f(s))+\mathcal X(v(s)))
       +\left(\int_I\mathcal P_q(f;B_{16})\dd s\right)^{1/q}\le C,
                                                        \label{eq:unitbounds}\\
 &\partial_s f+e\,\divg(vf)+\Lambda^\beta f
              =\int\phi(e\,\divg(vf)+\Lambda^\beta f).\label{eq:mod}
\end{align}
For each $D\ge2$ choose $\chi_D$ equal to one on $B_{2D}$ and
supported in $B_{4D}$. On $B_D$ rewrite \eqref{eq:mod} as
\begin{equation}\label{eq:truncated}
 \partial_s f+e\,\divg(vf)+\Lambda^\beta(\chi_D f)=g_D,
                      \qquad |g_D|\le C_D .
\end{equation}
The average of the local part is bounded by testing against
$\Lambda^\beta\phi$. The exterior term is integrated against the
difference of its kernel and its $\phi$-average. Its absolute value
is bounded by $C_D\int_{|y|>2D}|f(y)||y|^{-3-\beta}\dd y$.
This cancellation is used before estimating any of the individual
terms at infinity.

Take a sequence $e_n\downarrow0$. Weak compactness on bounded sets
and a diagonal extraction give a limit $f_\infty$ with the same
growth bound and zero $\phi$-average. Indeed \eqref{eq:truncated} bounds
$\partial_s f_n$ in $L^\infty(I;H^{-4}(B_D))$.
By \eqref{eq:unitbounds}, compactness of $W^{\beta/q,q}(B_{16})$
in $L^q$ and the compactness theorem of Simon~\cite{Simon},
\begin{equation}\label{eq:lq}
 f_n\longrightarrow f_\infty\quad\text{in }L^q(I\times B_{16}).
\end{equation}
For every compactly supported test of spatial integral zero at each
time, the limit satisfies
\begin{equation}\label{eq:limit}
      \partial_s f_\infty+\Lambda^\beta f_\infty=0
                         \quad\text{modulo spatial constants}.
\end{equation}
In fact the nonlinear term tends to zero locally, and the tail
for the fractional Laplacian of the test integrated against $f_n$
beyond $R$ is $O(R^{\sigma-1-\beta})$. The same identity holds for
Schwartz spatial tests of integral zero. To see continuity under
Schwartz approximation, split the singular integral for the test
at distance one from the evaluation point $x$. Use its first
derivatives inside, rapid decay for $|y|\ge|x|/2$ outside, and
subtract $|x|^{-2-\beta}$ from the kernel for $|y|<|x|/2$, using
the zero integral. This bounds the differentiated test by
$C(1+|x|)^{-3-\beta}$ in terms of finitely many Schwartz seminorms.
Preserve the zero integral in a compact approximation by a multiple
of $\phi$.

We give the interior estimate needed from \eqref{eq:limit}.
Choose a common Lebesgue time $s_0\in(-7/8,-3/4)$ for a countable
dense family of tests on all dyadic Fourier annuli, with
$\mathcal X(f_\infty(s_0))\le C$. On each annulus the Fourier
distribution propagates by the multiplier
$e^{-(s-s_0)|\xi|^\beta}$, as follows by testing the linear ODE
with the integrating factor. For $s>-1/2$ in $I$ the kernel of
a differentiated smooth dyadic piece is bounded by
\[
 C_N 2^{3j} e^{-c2^{j\beta}}(1+2^j|x|)^{-N}.
\]
This follows by rescaling the annulus and integrating by parts.
On any fixed ball the convolution for $j\le0$ costs at most
$C 2^{(1-\sigma)j}$, and for $j>0$ the exponential absorbs all
powers from the local norm. The low frequency remainder at the
current time tends to zero after differentiation by the same
$2^{(1-\sigma)j}$ bound. Higher spatial derivatives and further
time derivatives of each differentiated field have the extra
multipliers $O(2^j)$ and $O(2^{j\beta})$, respectively.
The zero $\phi$-average fixes the constant. Thus $f_\infty$ has
bounded derivatives of every order on fixed spatial balls for
$s>-1/2$, with in particular
\begin{equation}\label{eq:heatgradient}
          \|f_\infty\|_{L^\infty_s C^1(B_{16})}\le C
                          \quad(s>-1/2).
\end{equation}

\subsection{Subtraction of the limit at the endpoint}
Write $w=f_n-f_\infty$, suppressing the index on $w$.
We claim, with $I'=I\cap(-1/4,1)$,
\begin{equation}\label{eq:upgraded}
 \esssup_{s\in I'}\|w(s)\|_{L^q(B_5)}^q
              +\int_{I'}\mathcal P_q(w;B_5)\dd s\longrightarrow0 .
\end{equation}
Apply the shifted inequality of Section~\ref{sec:entropy} with
shift $f_\infty$ on $B_7$ and use \eqref{eq:truncated} with $D=8$.
The fractional term becomes $F'_q(w)\Lambda^\beta(\chi_8 w)$.
Apart from $-e_n v_n\cdot\nabla f_\infty$ the scalar source is
uniformly bounded there, by \eqref{eq:truncated} and the local smooth
bounds for $f_\infty$. Use a spatial cutoff equal to one on $B_5$,
supported in $B_6$, and a time cutoff rising in $(-1/2,-1/4)$.
The time cutoff term and bounded source tend to zero by
\eqref{eq:lq}.
Writing $q'=q/(q-1)$, the term with $\nabla f_\infty$
costs $O(e_n)$ by H\"older. The transport on the cutoff costs at most
\[
 C e_n\|v_n\|_{L^\infty_s L^q(B_6)}
        \int_{I\cap(-1/2,1)}\|w(s)\|_{L^{q q'}(B_6)}^q\dd s
          \le C e_n .
\]
Here $q'\le2/(2-\beta)$. We used the continuous Sobolev embedding
of $W^{\beta/q,q}$ including equality, and the given pair energy
in \eqref{eq:unitbounds}.

For clarity, orient each pair in the fractional term so that the
spatial cutoff is larger at the first point. On $B_{16}^2$ the part
with the smaller cutoff at both points is nonnegative and controls
$\mathcal P_q(w;B_5)$ by monotonicity of $F'_q$. The difference
of cutoffs leaves a kernel bounded by $C |y-z|^{-1-\beta}$ times
$|w(y)|^{q-1}(|w(y)|+|w(z)|)$. Its integral tends to zero by
\eqref{eq:lq} and $\beta<1$. Outside $B_{16}$ the kernel is
separated from the support of the test and the exterior integral
is bounded using \eqref{eq:unitbounds}, with the fixed truncation.
It is multiplied by a locally integrable power $|w|^{q-1}$ tending
to zero in $L^1$. A variable terminal cutoff now gives
\eqref{eq:upgraded}. This step uses the local entropy inequality
only at the single power $q$.

\subsection{Iteration}
Choose $0<\mu<1/64$ with $\mu^\beta<1/4$.
In the normalized cylinder the smaller center solves
$Y'=e_n\bar v_{n,\mu}(s,Y)$ with $Y(0)=0$. It stays within
$C_\mu e_n$ of zero for $|s|<\mu^\beta$, by \eqref{eq:unitbounds}
until a first exit from $B_1$.
On radii $\mu\le R\le1$, replacing $f_n$ by $f_\infty$ in
the averages and the subtracted mean at $\mu$ costs $o(1)$ by
\eqref{eq:upgraded}, for fixed $\mu$. By \eqref{eq:heatgradient}
the resulting weighted averages cost at most
$C\sup_{\mu\le R\le1}(\mu/R)^\sigma R=C\mu^\sigma$.
For $R\ge1$ the averages over shifted balls satisfy the original
growth bound up to a constant, and the subtracted mean is bounded by
$C+o(1)$. For the pair energy the $q$th power before amplitude
rescaling has factor $\mu^{-2}$ times the integral over the new
time interval and the moving ball of radius $16\mu$. This is
$O(\mu^q)+o(1)$ by \eqref{eq:heatgradient} and
\eqref{eq:upgraded}. Consequently
\[
          \limsup_n E_{\mu r}/e_n\le C\mu^{\sigma-a}.
\]
Here each $r$ belongs to the corresponding member of the sequence.
Choosing $\mu$ first and then reducing the smallness threshold
gives, for both forms of the test,
\begin{equation}\label{eq:excess}
 E_{\mu r}\le\mu^{\gamma-a}E_r
                       \qquad\text{whenever }E_r\le e_0 .
\end{equation}

To obtain a full neighborhood, start a backward test of radius
$1/2$ at any endpoint $(s,z)$ with $|z|<1/2$, $s\in I$ and
$|s|<(1-2^{-\beta})/2$ in the parent variables. Here we use the
parent fields before division by $e$. Its path stays in $B_1$
by the same argument. Inclusions of balls, the difference of the
averages and \eqref{eq:unitbounds} bound this first test by $C e$.
Reduce $e_*$ to make this at most $e_0$. Thus the backward tests
at $b_j=\mu^j/2$ have size at most $C e b_j^{\gamma-a}$.

At every fixed scale the bounded solution has a weakly continuous
representative in local $L^q$ by Section~\ref{sec:entropy}.
Spatial translation by the continuous path preserves this property.
Hence lower semicontinuity gives at the endpoint itself
\[
 \left(\fint_{B_{b_j}(z)} |F(s,y)-\bar F_{b_j}(s,z)|^q\dd y
                                      \right)^{1/q}
        \le C e b_j^\gamma .
\]
The estimates extend to intermediate radii by inclusion and replacing
the mean. On concentric balls the successive averages then differ
by at most $C_\mu e b_j^\gamma$. Their limits give a representative.
Comparing the averages at two centers using a containing ball of
radius comparable to the distance gives the claimed spatial
H\"older estimate on a smaller ball. This comparison takes place
at a single time and does not require a temporal embedding.
Rescaling proves Proposition~\ref{prop:chart}.

\begin{cor}\label{cor:oscchart}
Suppose that for $|s|<1$ in the variables of \eqref{eq:chartenergy}
we have $|F(s,y)|\le h(1+|y|)^\eta$ with $a<\eta<1$.
For sufficiently small $h$ depending only on the exponents and
$\phi$, the center is regular.
\end{cor}
\begin{proof}
Take any $q\ge2/\beta$ and $\max(\gamma,\eta)<\sigma<1$ with $\gamma>a$.
By \eqref{eq:rx}, the relative velocity is $O(h)$ in every fixed
local $L^q$ norm. Equation \eqref{eq:truncated} for $F$, with
nonlinear coefficient one, has source bounded by $C_D(h+h^2)$.
On any fixed ball and any shorter time interval, the localized
$q$ entropy used for \eqref{eq:upgraded}, now without subtracting
a limit, bounds the integrated pair energy by $C(h^q+h^{q+1})$.
Indeed the transport is bounded directly by the pointwise bound
on $F$ and the local velocity norm.
The center for radius $1/2$ stays within $Ch$ of zero by
\eqref{eq:rx}. The pair bound on $B_{10}$ for $|s|<2^{-\beta}$
and the growth estimate give size at most $Ch$ at this new scale.
Proposition~\ref{prop:chart} applies.
\end{proof}

\section{Propagation from one earlier time}\label{sec:slice}

The test in this section requires information at a single spatial
center and a single time. No radius smaller than $r$ enters the test.
We work on a fixed slab as in Definition~\ref{def:suitable}, with
$M\ge1$ bounding the scalar in $L^\infty$ and $L^\infty_t L^2_x$.
Fix the parameters
\begin{equation}\label{eq:slicepar}
 q\ge 2/\beta,\qquad z=1-2/q,\qquad 0<b_1<2/q,\qquad 0<\xi<\beta.
\end{equation}
Here and below $q$ is finite. Put $B_L^*=\max(1,(rL/r^\xi)^{b_1})$
and $W_L=L B_L^*$ for $L=1,2,4,\ldots$.

\begin{thm}\label{thm:slice}
For all sufficiently small $r>0$ suppose the interval from
$t_*-2r^\beta$ to $t_*+r^\beta$ lies in the slab.
For some Lebesgue time $t_0\in(t_*-2r^\beta,t_*-r^\beta)$ let
$x_0=X_r(t_0)$ for the path \eqref{eq:center}.
There is a constant $\delta_0>0$ such that if, simultaneously
for $L=1,2,4,\ldots$ and $R=rL$,
\begin{equation}\label{eq:slice}
 \left(\fint_{B_{2R}(x_0)}
    |\theta(t_0)-\bar\theta_R(t_0,x_0)|^q\right)^{1/q}
                   \le \delta_0 r^a L^z B_L^* ,
\end{equation}
then the tube
\[
         |t-t_*|<c r^\beta,\qquad |x-X_r(t)|<cr
\]
is regular. The same assertion holds on the backward part up
to $t_*$ if only the slab to its left is available.
Here $c,\delta_0$ depend on the parameters and $\phi$, and the
threshold on $r$ may also depend on $M$.
\end{thm}

At $q=2/\beta$ the right hand side is just $\delta_0 R^a$
when $R\le r^\xi$. The test allows an increase at larger radii.
The Lebesgue times can be chosen independently of the path and
of $r$. Take Lebesgue points in $L^q$ on a countable exhaustion
of physical space by balls. These remain Lebesgue points for
localized powers after any fixed translation along a continuous
path, by translation continuity at the time in question, the
triangle inequality and the slab bound.

\begin{proof}
Use the same path $X_r$ for every $L$. In the coordinates of
Section~\ref{sec:chart} on $-2<s<1$, write
\[
 f(s,y)=r^{-a}\theta(t,X_r(t)+ry),\qquad
 V(s,y)=r^{-a}(u(t,X_r(t)+ry)-\bar u_r(t,X_r(t))).
\]
Thus $f$ solves the unit-diffusivity equation with drift $V$.
Let $\psi$ be a smooth cutoff equal to one in $B_1$, supported in
$B_2$, with values in $[0,1]$. Set
\begin{align}
 m_L(s)&=\int\phi_L f(s),\qquad w_L=f-m_L,\qquad
 k_L=W_L^{-q}\int\psi(y/L)^2 |w_L|^q\dd y,\nonumber\\
 K^q&=\sup_L k_L,\qquad d_L=W_L^{-q}\mathcal P_q(f;B_L).
                                                    \label{eq:locals}
\end{align}
For fixed $r$, $k_L\le C_r L^{2-q}$ uniformly in time. Also
$\sup_L\int_{-2}^1 d_L\dd s<\infty$. Indeed, bound $q$th powers of
differences by squares times $(2Mr^{-a})^{q-2}$. The square
difference density has time integral over $B_L$ at most
$C_r(1+L^2)$ by the slab energy, also for a periodic lift.
No uniform estimate in $r$ is used in these two assertions.

\smallskip\noindent
\emph{Velocity at the two ranges of radii.}
For each dyadic $D\ge L$,
\begin{equation}\label{eq:telescoping}
 \|w_L\|_{L^q(B_D)}\le C K W_D,\qquad
 \fint_{B_D}|w_L|\le C K W_D D^{-2/q}.
\end{equation}
Indeed the difference between $m_D$ and $m_{2D}$ is bounded by
$C K W_{2D} D^{-2/q}$. These bounds sum geometrically up to scale
$D$, since $W_D D^{-2/q}$ grows at least as a power $z>0$.
It grows at most as a power $z+b_1<1$. Hence
\begin{equation}\label{eq:telescopefar}
 \sum_{i\ge0}2^{-i}\fint_{B_{2^{i+3}L}}|w_L|
             \le C K W_L L^{-2/q}.
\end{equation}

On $B_{2L}$ we have a decomposition
\begin{equation}\label{eq:velocity}
 V/L=v_1+v_2,\qquad \|v_1\|_{L^P(B_{2L})}+\|v_2\|_\infty
                      \le C K+o_r(1)
\end{equation}
where $P\ge2/\beta$ takes one of two fixed values. The small
term is uniform in $L$ and time. For $R\le r^\xi$ use $P=q$ and
$v_1=L^{-1}\RR(\mathbf1_{B_{8L}}w_L)$. Equation
\eqref{eq:telescoping} and $W_{8L}\le8^{1+b_1}L$ give the required
unnormalized norm. Its average at radius one is bounded by $CK$.
The separated difference of kernels costs at most
$C K W_L L^{-1-2/q}$ by \eqref{eq:telescopefar}. This accounts
for the remaining part of the velocity.

For $R>r^\xi$ choose $P$ so large that
$\beta-\xi-2(1-\xi)/P>0$. Bounded scalar amplitude gives
\begin{equation}\label{eq:velmean}
 \left(\fint_{B_{2R}(x)} |u-\bar u_R(t,x)|^P\right)^{1/P}
      \le C_P M,\qquad
 |\bar u_R|\le C M(1+\log^+(1/R)).
\end{equation}
The first follows by the same local and far splitting as
\eqref{eq:rx}, with constant growth, taking the mean at radius
$R$. For the second telescope up to one and bound means at
$R\ge1$ by the $L^2$ norm, using periodicity as needed.
Take $v_1$ to be the scaled difference from this radius-$R$
average. Its $L^P$ norm is at most
\[
 C_P M\frac{r^\beta}{R} L^{2/P}
     \le C_P M r^{\beta-\xi-2(1-\xi)/P}.
\]
The difference of the two averaged velocities, after scaling,
is bounded by $C M r^{\beta-\xi}(1+|\log r|)$. This proves
\eqref{eq:velocity}.

\smallskip\noindent
\emph{The scalar reference.}
Suppose $K\le\eta$ almost everywhere on an interval, with
$\eta\in(0,1)$ to be chosen. Take $r$ so small that the remainder
in \eqref{eq:velocity} is at most $\eta$. Use a cutoff $\omega_L$
equal to one on $B_{4L}$ and supported in $B_{8L}$, obtained
by dilating a fixed smooth cutoff. The equation for $w_L$ on
$B_{2L}$ is
\[
  \partial_s w_L+V\cdot\nabla w_L+
           \Lambda^\beta(\omega_L w_L)=g_L,\qquad
  |g_L|\le C K W_L L^{-2/q}.
\]
Indeed $-m_L'$ supplies the $\phi_L$-average of transport and
diffusion. Testing transport against $\phi_L$ costs
$C\fint_{B_L}|V/L||w_L|\le C\eta K W_L L^{-2/q}$ by
\eqref{eq:velocity} and $L\ge1$. Test the truncated diffusion
against $\Lambda^\beta\phi_L$. For the exterior subtract the
$\phi_L$-average before estimating. The difference kernel is
bounded by $C L |y'|^{-3-\beta}$ for $|y'|\ge4L$.
The two diffusion terms together cost $C L^{-\beta}K W_L L^{-2/q}$
by \eqref{eq:telescoping}--\eqref{eq:telescopefar}.
For fixed $r,L$ the reference is Lipschitz by the weak equation.
The shifted entropy has source $F'_q(w_L)g_L$.

\smallskip\noindent
\emph{Absorption at the critical exponent.}
Test the shifted entropy against $\psi(y/L)^2$. The fractional
pairing controls $c W_L^q d_L$ up to an error at most
$C L^{-\beta}\|w_L\|_{L^q(B_{8L})}^q$. For pairs in $B_{8L}^2$
this follows by orienting the cutoffs as in the proof of
\eqref{eq:upgraded}. The integral of the error kernel on a ball of
radius $16L$ is bounded by
$C L^{-1}\int_0^{16L}\rho^{-\beta}\dd\rho$.
Pairs with the second point outside $B_{8L}$ contribute
nonnegatively for the truncated field. The integral of the source
is at most $C K^q W_L^q$ by \eqref{eq:telescoping}.
For transport,
\begin{align*}
 \int_{B_{2L}} |V/L||w_L|^q
 &\le C\eta\left(\|w_L\|_{L^{qP/(P-1)}(B_{2L})}^q
                       +\|w_L\|_{L^q(B_{2L})}^q\right)\\
 &\le C\eta (W_{2L}^q d_{2L}+K^q W_L^q).
\end{align*}
Here $P\ge2/\beta$ ensures $qP/(P-1)\le2q/(2-\beta)$.
At the upper exponent the fractional Sobolev estimate for
$W^{\beta/q,q}$ costs the pair integral plus
$C L^{-\beta}\|w_L\|_{L^q(B_{2L})}^q$. Interpolate with the
unnormalized $L^q$ norm for intermediate exponents. Differences
remove the choice of $m_L$. Since $W_{2L}/W_L\le2^{1+b_1}$, we obtain
\begin{equation}\label{eq:propenergy}
 k_L(s)+c\int_{s_0}^s d_L
 \le k_L(s_0)+C\int_{s_0}^s K^q+C\eta\int_{s_0}^s d_{2L},
 \qquad s_0=(t_0-t_*)/r^\beta .
\end{equation}
All these inequalities hold at common Lebesgue points. Discard
$k_L(s)$ and take the supremum of the integrals over $L$, which
is finite for fixed $r$. Choose $\eta$ small to absorb the last
term. Substitute back into \eqref{eq:propenergy} and apply Gronwall
on an interval of length at most three to obtain
\begin{equation}\label{eq:gronwall}
      K(s)^q+\sup_L\int_{s_0}^s d_L\le C K(s_0)^q .
\end{equation}

\smallskip\noindent
\emph{Time representatives.}
The assumption $K\le\eta$ propagates. Indeed for fixed $r,L$ the
local entropy, without absorption, gives $k'_L\le h_L$ in
distributions for some $h_L\in L^1$ on this interval. All terms
have this integrability by the fixed-scale boundedness, local
energy and the pairing in Definition~\ref{def:suitable}.
Thus between any two ordered Lebesgue points the increase
is at most the intervening integral of $|h_L|$.
The bound $C_r L^{2-q}$ puts all sufficiently large indices
below $(\eta/4)^q$. For the remaining finite family the absolute
continuity of these integrals provides a common positive time
increment over which $K$ can grow from at most $\eta/2$ to at
most $\eta$. By \eqref{eq:slice}, $K(s_0)\le C\delta_0$.
Choose $\delta_0$ so that \eqref{eq:gronwall} always returns
$K\le\eta/2$. Starting at $s_0$ and then at common Lebesgue
points in the second half of each increment proves
\eqref{eq:gronwall} throughout.

Finally take $\max(a,z+b_1)<\sigma<1$ and $a<\gamma<\sigma$.
Equation \eqref{eq:telescoping} at $L=1$ bounds
$\mathcal X(f-m_1)$ by $CK$ using dyadic enlargement. The
integral of $d_{16}$ controls the pair part of \eqref{eq:chartenergy}
since $W_{16}\le16^{1+b_1}$. Decrease $\delta_0$ once more and
apply Proposition~\ref{prop:chart}.
\end{proof}

\section{Counting the singular set}\label{sec:dimension}

Let $2/3\le\beta<1$, $q=4/(2-\beta)$ and $d=5-3\beta$.
The inequality $q\ge2/\beta$ is precisely the restriction on $\beta$.
Take, for example, $b_1=1/(2q)$ and $\xi=\beta/2$ in
Theorem~\ref{thm:slice}. Work on nested time slabs $J\Subset J'$
inside the domain, taking $r$ sufficiently small. For $R>0$ define
\begin{equation}\label{eq:density}
 \D_R(t,x)=\int_{|h|\le4R}
       \frac{|\theta(t,x+h)-\theta(t,x)|^2}{|h|^{2+\beta}}\dd h .
\end{equation}
The full density $\D_\infty$ belongs to $L^1(J'\times\xx)$.
For a torus this follows by unfolding the fractional kernel, or
by integrating each Fourier mode against the plane difference
kernel. Hence $\|\D_R\|_1\to0$ as $R\downarrow0$.

\subsection{Bad slices and bad anchors}
Write $\mathcal N_r$ for the set in $J'\times\xx$ failing at least
one inequality \eqref{eq:slice} centered at the point in question.
By Sobolev--Poincar\'e at order $\beta/2$,
\[
 \|\theta(t)-\bar\theta_R(t,x)\|_{L^q(B_{2R}(x))}^2
               \le C\int_{B_{2R}(x)} \D_R(t,y)\dd y .
\]
Thus a failure implies, at $R=rL$,
\begin{equation}\label{eq:badcondition}
   \delta_0^2
    < C r^{3\beta-2}(B_L^*)^{-2}\fint_{B_{2R}(x)} \D_R(t,y)\dd y .
\end{equation}
Indeed $2-4/q-2a=3\beta-2$ and $2-4/q=2z$.

For $R\le r^\xi$ apply the spatial maximal inequality of weak
type $(1,1)$ to $\D_{r^\xi}$ at each time. The estimate for small
balls on the torus follows on a fixed finite union of adjacent
period cells. For $2^j r^\xi<R\le2^{j+1}r^\xi$, $j\ge0$, enlarge
the ball and the cutoff to the upper radius at a bounded cost.
Integrate over centers, using invariance under translation on both
domains. For every time interval $I\subset J'$ we have proved
\begin{align}
 |\mathcal N_r\cap(I\times\xx)|&\le C r^{3\beta-2} \int_I H_r(t)\dd t,
                                                    \label{eq:countn}\\
 H_r(t)&=\int_{\xx}\left(\D_{r^\xi}
      +\sum_{j\ge0}2^{-2b_1j}\D_{2^{j+1}r^\xi}\right)(t,y)\dd y .
                                                     \label{eq:hr}
\end{align}
The integral of $H_r$ over $J'$ tends to zero by dominated convergence.

For an anchor $(t_*,x_*)\in J\times\xx$ let $t_s=t_*+r^\beta s$.
Consider the measurable set $\B_r$ of anchors satisfying
\[
           \int_{-2}^{-1}\mathbf1_{\mathcal N_r}
                       (t_s,X_r(t_s))\dd s=1 .
\]
For fixed $s$ the translation in time preserves length and the map
in space for each pair of times preserves area. Hence
\begin{equation}\label{eq:badanchors}
           |\B_r|\le|\mathcal N_r|=o(r^{3\beta-2}).
\end{equation}
Outside $\B_r$ there is a common Lebesgue time satisfying
\eqref{eq:slice}. Theorem~\ref{thm:slice} gives an open regular tube.
In particular
$\Sigma\cap(J\times\xx)\subset\B_r$ for every sufficiently small
$r$. At $\beta=2/3$ this already proves the zero measure assertion.

\subsection{From moving tubes to Euclidean covers}
By \eqref{eq:velmean} every regular tube just obtained contains
the ordinary open ball about its anchor of radius $c_M r/\log(e/r)$
for a sufficiently small constant $c_M$. If $K$ is compact in the
interior of the slab, then
\begin{equation}\label{eq:volume}
 \left|\{z:\operatorname{dist}(z,\Sigma\cap K)<c_M r/\log(e/r)\}\right|
                                                =o(r^{3\beta-2}) .
\end{equation}
Indeed every anchor in that neighborhood belongs to $\B_r$.
Packing disjoint balls of half that radius gives upper box
dimension at most $3-(3\beta-2)=d$.

To recover the exact Hausdorff measure we bound the averaged speed
on countably many parts of the singular set. For any
$3-\beta<\ell<d$, define the finite measure
\[
  \dd\omega(t,x)=
       \int_{\R^2}\frac{|u(t,x+h)-u(t,x)|^2}{|h|^{2+\beta}}\dd h
                         \dd x\dd t
\]
on the enlarged slab. Finiteness follows from the $L^2$ multiplier
bound. Outside a set of finite $\HH^\ell$ measure on the fixed slab,
hence of zero $\HH^d$ measure, for all sufficiently
small $R$,
\begin{equation}\label{eq:densitybound}
             \omega(B^{(3)}_{10R}(t_*,x_*))\le R^\ell ,
\end{equation}
where the ball is Euclidean in space-time. Indeed failure at
arbitrarily small radii gives a cover of finite $\ell$-cost by
the disjoint ball covering lemma.

For dyadic $R$ let $U_R=\bar u_R-\bar u_{2R}$. For any sufficiently
large finite $m$ we have
\begin{align}
 |U_R(t,x)|^2&\le C R^{\beta-2}
    \int_{B_{2R}(x)}\int_{\R^2}
      \frac{|u(t,y+h)-u(t,y)|^2}{|h|^{2+\beta}}\dd h\dd y ,
                                                \label{eq:jump}\\
 \|\partial_t U_R\|_\infty&\le C_m R^{-1-2/m} \quad (0<R<1).
                                                \label{eq:spike}
\end{align}
For \eqref{eq:jump} apply Jensen to the two averages, comparing
separations at most $4R$ with the fractional kernel.
For \eqref{eq:spike} use
$\partial_t u=-\divg\RR(u\theta)-\Lambda^\beta u$, with $\RR$
acting on each flux component. The two undifferentiated fields
$\RR(u\theta),u$ are bounded in $L^\infty_t L^m_x$ by the slab
bounds and Riesz estimates. For the divergence term use the
$L^{m'}$ norm of the differentiated averaging kernel. The fractional
term costs $C_m R^{-\beta-2/m}$ by splitting the plane integral
at $R$, using the suprema of the averaged field and its gradient.
This also proves \eqref{eq:spike} on periodic lifts.

Choose $\epsilon_1>0$ and $m$ with
$3-\beta+3\epsilon_1+2/m<\ell$.
If $|U_R|>R^{\epsilon_1}$ anywhere in $B_{4R}^{(3)}(t_*,x_*)$,
then at the same spatial point this increment persists at half
height for a time of at least $c R^{1+\epsilon_1+2/m}$ by
\eqref{eq:spike}. By \eqref{eq:jump} the left hand side of
\eqref{eq:densitybound} is at least
$c R^{3-\beta+3\epsilon_1+2/m}$, a contradiction for small $R$.
On each set where \eqref{eq:densitybound} holds below a fixed
threshold, summing increments from dyadic $r$ to a fixed scale
therefore gives a uniform bound
\begin{equation}\label{eq:localspeed}
  \sup_{B_{4r}^{(3)}(t_*,x_*)}|\bar u_r|\le C .
\end{equation}
The finitely many large scales are covered by \eqref{eq:velmean}.
By the latter estimate on increments between comparable radii
(the same mean oscillation bound), \eqref{eq:localspeed} holds
for arbitrary small $r$ as well, enlarging to the next dyadic
radius.

For each of these sets intersected with $\Sigma\cap K$, its
$c' r$-neighborhood lies in $\B_r$ for $c'>0$ sufficiently small
depending on the set. To see this, connect an anchor in the
neighborhood to the time of the nearby singular point along
\eqref{eq:center}. Up to a first exit from the ball in
\eqref{eq:localspeed}, the displacement is at most $Cc'r$.
Choosing $(1+C)c'<\min(1,c)$ prevents exit and puts the singular
point inside the regular tube if the anchor is outside $\B_r$.
Thus \eqref{eq:badanchors} gives zero upper Minkowski content at
dimension $d$ on each such set. The countable union and the
exceptional set in \eqref{eq:densitybound} have zero $\HH^d$
measure. Exhaustion proves the full Hausdorff assertion.

\subsection{Spatial sections}
Write $\Sigma_t=\{x:(t,x)\in\Sigma\}$, and let $U_r^x$ denote
a spatial $r$-neighborhood. At the exact anchor time no speed bound
is needed. Applying the same area-preserving change of variables
to the integral defining $\B_r$ at fixed $t_*=t$ gives
\begin{equation}\label{eq:timeslice}
 |U_{cr}^x(\Sigma_t)|\le C r^{2\beta-2}
             \int_{t-2r^\beta}^{t-r^\beta}H_r(s)\dd s .
\end{equation}
The right hand side is $o(r^{3\beta-2})$ for almost every $t$.
Indeed, take common Lebesgue points of the spatial integrals of
$\D_\infty$ and $\D_{2^{-j}}$, $j\ge0$, with finite full density
and truncated densities tending to zero. For each fixed term
in \eqref{eq:hr} use an arbitrary fixed dyadic upper cutoff and
then send it to zero. The full density controls the summable tail.
This proves zero upper Minkowski content at dimension $4-3\beta$
for almost every spatial section.

More precisely, for $4-3\beta<s\le2$ the times with positive
upper spatial $s$-dimensional Minkowski content form a set of
zero $\HH^{(4-2\beta-s)/\beta}$ measure. Indeed the finite,
absolutely continuous measure
$\dd m(t)=\int_\xx \D_\infty(t,x)\dd x\dd t$ must then satisfy
\[
 m((t-2r^\beta,t+2r^\beta))\ge c_t r^{4-2\beta-s}
\]
along a sequence of scales, by \eqref{eq:timeslice}.
On each set with $c_t\ge1/n$, a disjoint interval covering
gives finite Hausdorff measure at the indicated exponent.
Since the exponent is strictly less than one, this set has
zero length and hence zero $m$ measure. Repeating the covering
inside open sets of arbitrarily small $m$ measure gives the
claim. The estimate permits exceptional times and does not imply
smoothness at any prescribed final instant.

\section{Oscillation at small rescaled diffusivity}\label{sec:smoothing}

Only the local scalar pair energy will have to be small. We use
scalar information outside the ball through a growth bound, which
can exceed the order of the diffusion. We retain a second exponent
$b$ for the counting argument. Put
\[
  2-2\beta\le b\le\beta<1,\quad
  p_0=\frac4{2-b},\quad \kappa=\frac{2-b}{\beta},\quad
  D_b(f;B)=
      \iint_{B\times B}\frac{|f(y)-f(z)|^2}{|y-z|^{2+b}}\dd y\dd z .
\]
We use $\phi$ from Section~\ref{sec:chart}. On $-1<s<1$ consider
fields with $\int\phi f=\int\phi v=0$ and $v=\RR f$ modulo constants.
Suppose
\begin{equation}\label{eq:normal}
 \partial_s f+\lambda \divg(vf)+\eps\Lambda^\beta f=B(s),
 \quad B(s)=\int\phi\{\lambda\divg(vf)+\eps\Lambda^\beta f\},
 \quad 0<\lambda,\eps\le1 .
\end{equation}
These are rescalings and translations of solutions in
Definition~\ref{def:suitable}. In particular the power inequalities
hold with right side $F'_p(f)B(s)$. We assume a finite global bound
on each such scalar $f$, with no uniformity required in that bound.

\begin{lem}\label{lem:osc}
Fix $0<\eta<1$, $C_0<\infty$ and $h>0$.
There is $\delta>0$, independent of $\lambda,\eps$ and the period,
such that
\begin{align}
 |f(s,y)|&\le C_0(1+|y|)^\eta,\label{eq:envelope}\\
 \int_{-1}^1D_b(f(s);B_{16})\dd s
                   &\le\delta\,\eps^\kappa \label{eq:smallpair}
\end{align}
imply $|f|\le h$ almost everywhere on $(-1/2,1/2)\times B_2$.
\end{lem}

\begin{proof}
All constants in this proof may depend on the fixed parameters and
on $\phi$. Take $0<\delta\le1$. Write $d=\eps^{1/\beta}$, $L=1/d$
and $w(s,z)=f(s,dz)$, $V(s,z)=v(s,dz)$.
Spatial norms in $z$ are unnormalized. Sobolev--Poincar\'e gives
\begin{equation}\label{eq:mixed}
 \|w\|_{L^2_sL^{p_0}(B_{16L})}\le C\sqrt\delta,\qquad
 \|w\|_{L^\infty((-1,1)\times B_{16L})}\le C .
\end{equation}
Indeed, apply the inequality of order $b/2$ on $B_{16}$ and replace
the mean by the $\phi$-average using H\"older's inequality. The factor
$d^{-2/p_0}$ cancels $\eps^{\kappa/2}$. A tilde over a spatial field
means evaluation at $y=dz$.

\smallskip\noindent
\emph{An entropy inequality on the full plane.}
For a fixed smooth cutoff $0\le\psi\le1$ supported in $B_{10}$ put
$g=\widetilde\psi w$. Multiplication by $\psi^p$ gives, for $p\ge2$,
\begin{equation}\label{eq:globalentropy}
 \partial_s F_p(g)+\lambda L\divg(V F_p(g))
       +F'_p(g)\Lambda^\beta g\le F'_p(g)\widetilde G,
\end{equation}
where the source, evaluated before dilation, is
\[
 G=\mathbf1_{\supp\psi}
 \left(\lambda f v\cdot\nabla\psi+\psi B+
                   \eps[\Lambda^\beta,\psi]f\right).
\]
Here $F_p(z)=|z|^p$ and $\psi F'_p(\psi f)=\psi^p F'_p(f)$.
The equation can be tested on the lift before dilation.
For nonintegral powers take cutoffs flat at their zero set or
approximate $\psi^p$ in $C^1$. The commutator is absolutely convergent
near the diagonal since $\beta<1$.
In the commutator and the last term defining $B$, split $f$ with
a cutoff equal to one on $B_{12}$ and supported in $B_{14}$.
The local contribution is bounded by $C\eps$, using
$\Lambda^\beta\phi$ to estimate the average. In the exterior the
two kernels combine to give, up to a constant factor,
\[
 \eps\psi(y)\int\phi(x)
  (|y-y'|^{-2-\beta}-|x-y'|^{-2-\beta})\dd x .
\]
This is bounded by $C\eps |y'|^{-3-\beta}$. In particular
\begin{equation}\label{eq:source}
 |G|\le C\mathbf1_{\supp\psi}
       \left(|vf|+\int_{B_1}|vf|\dd x+\eps\right)
\end{equation}
by \eqref{eq:envelope}. Separate estimates of the two exterior
integrals would require more decay when $\eta\ge\beta$.

For $-1<s_0<t<1$ at Lebesgue points, integration of
\eqref{eq:globalentropy} gives
\begin{equation}\label{eq:energyg}
 \|g(t)\|_p^p+c\int_{s_0}^t
  [|g|^{p/2}]_{\dot H^{\beta/2}(\R^2)}^2\dd s
 \le\|g(s_0)\|_p^p+
     p\int_{s_0}^t\int |g|^{p-1}|\widetilde G|\dd z\dd s .
\end{equation}
Indeed $g$ has compact support, so the transport integrates to zero.
The uniform coercivity follows from Cauchy--Schwarz on the segment
between two values, with factor $4(p-1)/p\ge2$ for the difference
of the powers $|g|^{p/2}$. The local entropy uses the symmetrized
pairing of Section~\ref{sec:entropy}. All quantities here are finite
at fixed scale. A nonnegative time cutoff introduces its derivative
against $\int|g|^p$.

\smallskip\noindent
\emph{Initial power.}
In $B_{10L}$ the velocity is
\[
 V=\RR(\mathbf1_{B_{14L}}w)+V_{\rm out},\qquad
 \|V_{\rm out}\|_{L^\infty((-1,1)\times B_{10L})}\le C .
\]
The first transform is the full-plane operator. For the remainder
use the difference of far kernels, the growth bound with $\eta<1$
and the average of the near transform at scale $L$. The last average
is bounded by the $L^2$ estimate and $|w|\le C$ on $B_{14L}$.
Consequently
\[
 \|Vw\|_{L^2_s L^{p_0}(B_{10L})}\le C\sqrt\delta .
\]
For the near transform use its $L^{p_0}$ estimate and put the
remaining factor in $L^\infty$. For the far part use \eqref{eq:mixed}.
A spatial average at radius $L$, extended by a constant over $B_{10L}$,
has $L^{p_0}$ norm bounded by a fixed multiple of the original norm.
Thus \eqref{eq:source} gives
\[
 \|\widetilde G\|_{L^2_s L^{p_0}}\le
 C(\sqrt\delta+\eps L^{2/p_0})\le C .
\]
The last bound holds even when $\kappa=2$. Choose $\psi=1$ on $B_8$,
supported in $B_{10}$, and $s_0\in(-1,-7/8)$ with
$\|g(s_0)\|_{p_0}\le C\sqrt\delta$. By \eqref{eq:energyg} the
essential supremum $A$ of $\|g\|_{p_0}$ on $(s_0,1)$ satisfies
$A^{p_0}\le C+C A^{p_0-1}$. This proves
\begin{equation}\label{eq:initialpower}
  \|w\|_{L^\infty((-7/8,1);L^{p_0}(B_{8L}))}\le C .
\end{equation}

\smallskip\noindent
\emph{Iteration with a second cutoff.}
Now take $\psi=1$ on $B_2$ with support in $B_4$ and redefine
$g,G$ accordingly. Fix $P>\max(p_0,1+2/\beta)$.
Repeat the splitting of $V$ with the near ball $B_{8L}$.
By \eqref{eq:initialpower} and the uniform bound for $w$,
$\|w\|_{L^\infty_sL^P(B_{8L})}\le C_P$ for $s>-7/8$.
Thus \eqref{eq:source} gives
\begin{equation}\label{eq:finalsource}
 \|\widetilde G\|_{L^P((-7/8,1)\times\R^2)}\le C_P,\qquad
 \|g\|_{L^P((-7/8,1)\times\R^2)}\le C_P\delta^{1/P}.
\end{equation}
For the second estimate use $|g|^{P-p_0}\le C_P$,
\eqref{eq:initialpower} for $p_0-2$ powers of the spatial norm and
\eqref{eq:mixed} for the other two.

Let $\chi=1+\beta/2$, $P'=P/(P-1)$, $p_j=P(\chi/P')^j$ for
$j\ge0$, $a_j=1/2+2^{-j-2}$ and $Q_j=(-a_j,1)\times\R^2$.
Sobolev's inequality gives for each $p\ge2$ and each time interval $I$
\[
 \int_I\int |g|^{p\chi}
 \le C\left(\esssup_{s\in I}\int |g|^p\right)^{\beta/2}
             \int_I[|g|^{p/2}]_{\dot H^{\beta/2}(\R^2)}^2\dd s .
\]
For $j=0$ apply \eqref{eq:energyg} at $p=P$ using a cutoff rising
between $-7/8$ and $-a_0$. By \eqref{eq:finalsource} the supremum
and energy tend to zero with $\delta$, hence so does
$\|g\|_{L^{P\chi}(Q_0)}$.
For $j\ge0$ set
$Y_j=\max(\|g\|_{L^P(Q_j)},\|g\|_{L^{p_j\chi}(Q_j)})$.
For $j\ge1$ use a time cutoff with derivative at most $C2^j$
and set $p=p_j$. The two exponents $p$ and $(p-1)P'$ belong to
$[P,p_{j-1}\chi]$. Interpolation on $Q_{j-1}$, H\"older's inequality
against $\widetilde G$ and the last Sobolev estimate now give
\[
 Y_j\le (C_P 2^j p_j)^{1/p_j}
          \max(Y_{j-1},Y_{j-1}^{1-1/p_j}).
\]
The product of the prefactors is finite and
$\prod_{j\ge1}(1-1/p_j)>0$. Iteration bounds all $Y_j$ by
$C_P Y_0^{\prod_{j\ge1}(1-1/p_j)}$ when $Y_0\le1$. Taking the
limit and undoing the dilation proves the lemma.
\end{proof}

\section{A logarithmic refinement by varying the time scale}
\label{sec:intrinsic}

Here $2/3<\beta<1$, $d=5-3\beta$. The local oscillation result
of Section~\ref{sec:smoothing} allows a smaller derivative order
than the one in the energy. This gives a summable estimate over
the initial radii of a family of covers. We prove the following
refinement. For a gauge $g$ write $\HH^g$ for the Hausdorff
measure using cost $g(\operatorname{diam} U)$.

\begin{thm}\label{thm:gauge}
Let $W:[1,\infty)\to[1,\infty)$ be nondecreasing with
$\log W(t)=o(t)$ and $\int_1^\infty W(t)^{-1}\dd t=\infty$.
If $g(r)=r^d W(\log(1/r))$ is nondecreasing for sufficiently
small positive $r$, then $\HH^g(\Sigma)=0$.
In particular one can take $W(t)=t\log(e t)$.
\end{thm}

Fix
\[
  2-2\beta<b<\beta,\qquad \kappa=(2-b)/\beta<2,\qquad
  a<\eta<1,\qquad 0<\mu<1/64,\quad \mu^{1-\eta}<1/8.
\]
Work on the enlarged slab used above with $A_0=1+2M$. Let $m$
be a large positive integer. Define
\begin{align}
 R_0&=\mu^m,\quad R_j=\mu^j R_0,\quad A_j=A_0\mu^{\eta j},\nonumber\\
 \ell_j&=\lambda R_j/A_j,\qquad
       \eps_j=\ell_j/R_j^\beta=\lambda R_j^a/A_j ,
                                               \label{eq:intrinsic}
\end{align}
where $\lambda\in(0,1]$ is a sufficiently small fixed constant.
Stop at the first $N$ with $\eps_N\ge1$. Then
$1\le\eps_N<\mu^{a-\eta}$ and
$A_N/R_N^a\le\lambda$. In particular $N=am/(\eta-a)+O(1)$.

\subsection{A finite descent}
At an anchor $(t_*,x_*)$ write $X_j=X_{R_j}$,
$I_j=(t_*-\ell_j,t_*+\ell_j)$. On $-1<s<1$ take
$t=t_*+\ell_j s$ and set
\begin{equation}\label{eq:intrinsicfield}
 f_j(s,y)=\frac{\theta(t,X_j(t)+R_j y)
                         -\bar\theta_{R_j}(t,X_j(t))}{A_j}.
\end{equation}
Set $v_j$ similarly using the velocity. For $j<N$ they solve
\eqref{eq:normal} with $\lambda$ and $\eps_j$. For $0\le j<N$
we test
\begin{equation}\label{eq:jtest}
             \int_{-1}^1 D_b(f_j;B_{16})\dd s
                              \le \delta\eps_j^\kappa .
\end{equation}
Use Lemma~\ref{lem:osc} with $C_0=1$, $h=\mu^\eta/2$
to choose $\delta$.

We claim that if all tests before $j$ hold, then
\begin{equation}\label{eq:jgrowth}
    |f_j(s,y)|\le(1+|y|)^\eta\quad\text{a.e.}
\end{equation}
It holds at zero by the slab bound. Under \eqref{eq:jgrowth}, the
test at $j$ bounds the spatial oscillation of $\theta$ by $A_{j+1}$
on $B_{2R_j}(X_j(t))$ for almost every $|t-t_*|<\ell_j/2$.
Moreover $\|v_j(s)\|_{L^2(B_3)}\le C_\eta$ by \eqref{eq:rx}.
While $|X_{j+1}-X_j|\le R_j/4$ the relative speed is at most
$C_{\eta,\mu} A_j$ by the mean at relative scale $\mu$.
The displacement on $I_{j+1}$ is consequently at most
$C_{\eta,\mu}\lambda\mu^{1-\eta}R_j<R_j/4$ if $\lambda$
is sufficiently small. This closes the first-exit argument
in both directions.

Summing adjacent displacements gives
$|X_{j+1}-X_i|<R_i/3$ on $I_{j+1}$ for every $i\le j$.
If $R_{i+1}\le R_{j+1}|y|\le R_i$, both the point in
\eqref{eq:intrinsicfield} at stage $j+1$ and the support of its
mean are in the preceding oscillation ball at $i$. Thus
\[
 |f_{j+1}(s,y)|\le A_{i+1}/A_{j+1}
            =(R_{i+1}/R_{j+1})^\eta\le |y|^\eta .
\]
For $|y|<1$ use $i=j$ to get the bound one. Beyond $R_0$ use
$2M\le A_0$. This proves \eqref{eq:jgrowth}. At stage $N$
the normalized scalar for $E_{R_N}$ is bounded by
$\lambda(1+|y|)^\eta$, since $\ell_N\ge R_N^\beta$.
Choose $\lambda$ also small enough for Corollary~\ref{cor:oscchart}.
Thus every singular anchor has a first failing test.

\subsection{Cost of a first failure}
Define the weighted density and its integral on the enlarged slab by
\[
 G_R(t,x)=\int_{|h|\le32R}
  \left(\frac{|h|}R\right)^{\beta-b}
     \frac{|\theta(t,x+h)-\theta(t,x)|^2}{|h|^{2+\beta}}\dd h,
 \qquad \mathcal G(R)=\int_{J'}\int_\xx G_R .
\]
Since $b<\beta$, summing the geometric weights at each $h\ne0$
gives
\begin{equation}\label{eq:gsum}
                    \sum_{n\ge1}\mathcal G(\mu^n)<\infty .
\end{equation}
If the first failure is at $j$, put
$Q_j=\{(t,x):t\in I_j,\ |x-X_j(t)|<16R_j\}$.
Changing variables in \eqref{eq:jtest} gives
\begin{equation}\label{eq:resource}
 \int_{Q_j}G_{R_j}
   \ge \delta\,\eps_j^\kappa A_j^2\ell_j R_j^{2-\beta}
   =\delta\lambda^2 R_j^{2+2a}\eps_j^{\kappa-1}.
\end{equation}
In this formula the factor $R_j^{b-\beta}$ converting the pair
kernel to the weighted density is essential.

Restrict now to one bounded part of the singular set with a uniform
threshold in \eqref{eq:localspeed}. There are two geometric bounds.

First, each first-failure path satisfies
\begin{equation}\label{eq:uniformspeed}
              |\dot X_j|\le C\quad\text{on } I_j .
\end{equation}
If $\ell_j<R_j$ use \eqref{eq:localspeed} at $R_j$ at the
fixed spatial point $x_*$, and
$\|\nabla\bar u_{R_j}\|_\infty\le CM/R_j$ by \eqref{eq:velmean}.
If $\ell_j\ge R_j$ use instead the scale $\ell_j$. In this case
\eqref{eq:jgrowth} and \eqref{eq:rx} give along the path
\[
 |\bar u_{\ell_j}(t,X_j)-\bar u_{R_j}(t,X_j)|
       \le C A_j(\ell_j/R_j)^\eta
       \le C\lambda^\eta A_0^{1-\eta}.
\]
In either case, with $D=\max(\ell_j,R_j)$, the speed is bounded
by $C(1+|X_j-x_*|/D)$. Gronwall gives \eqref{eq:uniformspeed}.
The constants are independent of $m,j$.

Second, if two tubes at the same $j$ intersect, their centers
at any common time have distance at most $C R_j$. Take lifts
with separation at most $32R_j$ at an intersection time. If
the separation is $Z R_j$, the relative velocity is bounded by
\[
        C A_j(1+Z)^{\eta+2/P},\qquad P>2/(1-\eta).
\]
Indeed apply \eqref{eq:rx} at the first center with exponent $P$
and growth $\eta$, and estimate the unit average about the second
center by the norm on a ball of radius $2+Z$. Since the power
is less than one and $A_j\ell_j/R_j=\lambda$, Gronwall gives
the assertion on the overlap.

For each $j$ partition the anchor times into intervals of length
$\ell_j/2$. Inside each take a maximal disjoint subfamily of
the first-failure tubes at $j$. It is finite by \eqref{eq:resource}.
All the anchor times in that interval belong to the time interval
of every selected tube in it. The second bound puts each rejected
anchor within spatial distance $CR_j$ of a selected path at the
anchor time. By \eqref{eq:uniformspeed} the enlarged path can be
covered by at most $C(1+\ell_j/R_j)$ ordinary balls of radius
$C R_j$. Since $\ell_j/R_j\ge\lambda/A_0$, its total $d$-cost
is at most
\[
    C\ell_j R_j^{d-1}=C R_j^{2+2a}\eps_j .
\]
The selected tubes from distinct time intervals have bounded
overlap at fixed $j$, since their time lengths are $2\ell_j$
and they are disjoint within each group. By \eqref{eq:resource}
the full cover at starting index $m$ has $d$-cost bounded by
\begin{equation}\label{eq:costm}
 C_m=C\sum_{j<N}\eps_j^{2-\kappa}\mathcal G(\mu^{m+j}).
\end{equation}

At fixed $n=m+j$, the factors
$\eps_j=(\lambda/A_0)\mu^{a n-\eta j}<1$ increase geometrically
in $j$. Since $2-\kappa>0$, \eqref{eq:gsum} gives
$\sum_m C_m<\infty$. Take radius exactly $C R_j$ in each group, using a common enlargement
constant on the part under consideration. The diameters tend to
zero, and their logarithmic inverse sizes are at most $C'm$
since $j<N$. Their total $g$-cost is thus at most
$C_m W(C'm)$. Its limit inferior is zero because
$\sum_m W(C'm)^{-1}=\infty$. This proves zero gauge measure on
each part. Finally the exceptional set for \eqref{eq:densitybound}
has zero $g$-measure since $g(r)=o(r^\ell)$ for the $\ell<d$
used there. This proves Theorem~\ref{thm:gauge}.

\begin{rem}
At $\beta=2/3$ the interval $2-2\beta<b<\beta$ is empty.
The endpoint conclusion of Section~\ref{sec:dimension} uses
one earlier slice and avoids the double sum in \eqref{eq:costm}.
\end{rem}

\section{Classical regularity on the open set}\label{sec:regular}

We include the localization step to make precise the time regularity
used for a nonlocal equation. The global spatial threshold goes back
to Constantin and Wu~\cite{CW}. See also \cite[Appendix B]{CH1}
for a local version.

\begin{prop}\label{prop:classical}
On the regular set of Definition~\ref{def:suitable} the equation
holds classically. On each smaller cylinder the scalar is spatially
smooth and is twice continuously differentiable in time with locally
Lipschitz second derivative into every spatial $C^m$.
Conversely local classical regularity implies membership in the
regular set. Uniform spatial bounds hold up to a right endpoint
in the backward version of Proposition~\ref{prop:chart}.
\end{prop}

\begin{proof}
We give the details on compactly contained cylinders, using lifts
on the torus. Shrinking a cylinder can leave the final time
unchanged in a one-sided argument. Suppose the scalar is uniformly
$C^\rho$ in space there, $\rho>1-\beta$ nonintegral. The velocity
is also $C^\rho$ on a smaller cylinder, by the local Riesz estimate
on H\"older spaces and the separated smooth kernel for the exterior.
For the latter, spatial derivatives of positive order are integrable
at infinity. The undifferentiated value is bounded using a fixed
velocity average and \eqref{eq:velmean}.

Choose smooth nested compactly supported spatial cutoffs $\chi,\eta$
with $\eta=1$ near $\supp\chi$ in the smaller region.
On the plane set $w=\chi\theta$, $U=\eta u$. Then
\[
 \partial_t w+U\cdot\nabla w+\nu\Lambda^\beta w
       =(u\cdot\nabla\chi)\theta+\nu[\Lambda^\beta,\chi]\theta=:H.
\]
Here $U\cdot\nabla w=\divg(Uw)-w\divg U$ and
$\divg U=\nabla\eta\cdot u$ is $C^\rho$. The forcing $H$ is
bounded in $C^\rho$.
For the near scalar, integrate the product of
$\chi(x)-\chi(x+z)$ with $\theta(x+z)$ in the commutator.
The first factor is $O(\min(1,|z|))$ in $C^\rho$, integrable
against the singular kernel since $\beta<1$. The exterior
contribution uses only separated derivatives.

Write $\rho=m+\delta$ with $m$ a nonnegative integer and
$0<\delta<1$. For $h$ any derivative of order $m$ of $w$ the
equation has the same drift, with forcing bounded in $C^\delta$.
For $m\ge1$ this follows by the product rule, since all additional
terms have at most $m$ derivatives on each factor.
Let $P_j$ be a smooth real annular projection to frequencies of
size $2^j$, $j\ge1$, with kernel $K_j$. The commutator
$[U\cdot\nabla,P_j]h$ equals
\begin{align*}
 &\int\nabla K_j(x-y)\cdot(U(x)-U(y))(h(y)-h(x))\dd y\\
 &\qquad +\int K_j(x-y)\divg U(y)(h(y)-h(x))\dd y .
\end{align*}
This follows by integration by parts, subtracting a constant
from $h$. Thus with $\omega=\min(1,\rho)$ the commutator is
bounded by $C(2^{(1-\omega-\delta)j}+2^{-\delta j})$.
The projected forcing is $O(2^{-\delta j})$.

Set $h_j=P_j h$ and $M_j=\|h_j\|_\infty$.
At a point $x_0$ with $\epsilon h_j(x_0)=M_j$,
$\epsilon\in\{-1,1\}$, one has
\[
       \epsilon\Lambda^\beta h_j(x_0)\ge c 2^{\beta j} M_j .
\]
Indeed take a nonnegative Schwartz probability $k$ with Fourier
support sufficiently near zero, obtained by squaring and
normalizing a real band-limited function.
Then $k_j=2^{2j}k(2^j\cdot)$ satisfies $k_j*h_j=0$
and $k_j(z)\le C2^{-j\beta}|z|^{-2-\beta}$. Integrate the
nonnegative difference at the maximum against $k_j$.

Each projected equation gives an absolutely continuous path in
$C_0(\R^2)$, with derivative given by its right side including
transport and diffusion. This follows directly by expressing
the projected terms as convolutions with smooth integrable
kernels of the bounded localized fields and fluxes. They are
strongly measurable by separability and pointwise measurability.
At almost every time of differentiability of both the path and
its norm one can test at a norming point, using the spatial gradient
zero there. At norm zero the same upper inequality holds. Thus
\[
 M_j'+c\nu 2^{\beta j}M_j
     \le C(2^{(1-\omega-\delta)j}+2^{-\delta j}).
\]
After any fixed positive time margin this bounds $M_j$ by
$C2^{-j(\delta+\beta+\omega-1)}$. By the dyadic characterization
of nonintegral H\"older spaces~\cite{BCD}, or by summing the
dyadic blocks and their derivatives below and above the inverse
increment, this gains any positive amount strictly less than
$\beta+\omega-1$ avoiding integer endpoints. The gain can be kept
bounded away from zero starting with any fixed $\rho>1-\beta$.
Iteration with nested cutoffs proves all local spatial bounds.

We spell out the time conclusion. The $H^{-1}$ Lipschitz bound
and the local spatial bounds give continuous local paths in all
$C^m$ by compactness. For each component $R_i$ of $\RR$,
skew-adjointness gives
\[
 \int \theta\,(\partial_i\psi)R_i\theta
    =\tfrac12\langle\theta,[\partial_i\psi,R_i]\theta\rangle .
\]
The commutator is self-adjoint and maps $L^2$ to $H^1$ with
norm bounded by $C\|\psi\|_{H^4}$.
Indeed the multiplier $m_i$ satisfies
$\langle\xi\rangle|m_i(\xi)-m_i(\eta)|\le C\langle\xi-\eta\rangle$,
where $\langle\xi\rangle=(1+|\xi|^2)^{1/2}$. Use its derivative
bound when $|\xi-\eta|<|\xi|/2$ and boundedness otherwise.
The asserted estimate follows by Young's inequality since
$\|\langle\xi\rangle^2\widehat\psi\|_1\le C\|\psi\|_{H^4}$.
This includes the discrete zero mode. Taking differences of the
quadratic forms in time and using the $H^{-1}$ Lipschitz bound
therefore shows $\partial_t\theta\in C^{0,1}_t H^{-4}_x$ on the
slab. The diffusion term has the same property directly.

Separated kernels for $u,\Lambda^\beta\theta$ and their spatial
derivatives on an interior ball are smooth $H^4$ functions of the
integration variable, on the plane or on a period cell. Their
pairings with the exterior scalar are consequently $C^{1,1}$ in
time. For the localized part use the spatial bounds already proved
and the continuity of the operators from $C^{m+2}$ to $C^m$
on localized fields. The equation first gives continuity of
$\partial_t\theta$ into every local $C^m$, hence local Lipschitz
continuity of $\theta$ in those spaces. The same equation then
gives local Lipschitz continuity of $\partial_t\theta$ and finally,
by differentiating once, of $\partial_t^2\theta$. Each step may
use a smaller interior ball. The converse follows from bounded
spatial first derivatives on compact sets.
\end{proof}

This proof gives the classical regularity needed here. It makes
no assertion of unrestricted time differentiability in a region
where the exterior solution may be singular.

\section{A localized constraint at a first singularity}\label{sec:first}

We now assume a smooth unforced evolution on the left of $T$
with bounded scalar and $L^2$ norm there. A left singular point
is a point $x_*$ at which no spatial neighborhood has a uniform
$C^\gamma$ bound on a final time interval for any $\gamma>a$,
$\gamma<1$. We continue to take $\nu=1$.
Let $\tau=T-t$, $r=(2\tau/3)^{1/\beta}$, and anchor $X_r$
at $(T,x_*)$. In the variables of \eqref{eq:chartenergy}
let $f=F$ and $v$ be the analogous relative velocity, for
$-3/2\le s<0$. In particular the initial time in this interval
corresponds to $t$. Define
\begin{equation}\label{eq:pointnorm}
 b_j=2^{-j}\sup_{B_{2^j}}|f(-3/2,\cdot)|,\qquad
 \mathcal A=\sum_{j\ge0}b_j+\sup_{j\ge0}(1+j)b_j .
\end{equation}

\begin{thm}\label{thm:first}
At each left singular point $\mathcal A\ge c_\beta>0$ for every
sufficiently late $t$. In particular, with constants depending
on $\beta$ and the slab bounds,
\begin{equation}\label{eq:gradient}
 \|\nabla\theta(t)\|_{L^\infty(B_{C\tau\log(e/\tau)}(x_*))}
                         \ge\frac{c}{\tau\log(e/\tau)} .
\end{equation}
Thus even the integral in time of this shrinking-ball supremum
diverges. The constants in \eqref{eq:gradient} may depend also
on $\nu$ for the original equation.
\end{thm}

For comparison, the global gradient integral occurs in the
inviscid continuation criterion of Constantin, Majda and Tabak
\cite[Theorem 2.1]{CMT}. The frequency tests of Akridge and Bradshaw~\cite{AB}
address regularity in terms of relative scale sizes. The feature
of \eqref{eq:gradient} is its localization at a fixed point
at every sufficiently late time.

\subsection{A summable spatial tail}
In Proposition~\ref{prop:chart} one may replace $\mathcal X$
throughout the scalar test by
\[
  \mathcal Y(h)=\sum_{k\ge0}2^{-k}
                  \left(\fint_{B_{2^k}}|h|^q\right)^{1/q}.
\]
Here are the changes to its proof. For each fixed ball the local
$L^q$ bound on the relative velocity still follows by splitting
the Riesz transform. The exterior estimate is exactly a tail of
$\mathcal Y$. Only local velocity bounds are needed.
For the normalized scalars,
$(\fint_{B_R}|f|^q)^{1/q}\le CR$ for $R\ge1$ now suffices in
\eqref{eq:truncated} and for all zero-integral tests, with a
tail $O(R^{-\beta})$ in passing to \eqref{eq:limit}.
The limit has $\mathcal Y(f_\infty)\le1$ almost everywhere
by lower semicontinuity of every finite partial sum on time
intervals.

At frequencies $2^{-j}$, $j\ge0$, the bound for the differentiated
heat block on any fixed ball is at most
\[
 C_N 2^{-j}\sum_{i\ge0} 2^{-i(N-2)}
    \left(\fint_{B_{2^{i+j}}}|f_\infty(s_0)|^q\right)^{1/q}
\]
with a fixed enlargement of the radii if necessary. It is summable
in $j$ by $\mathcal Y$ for $N>3$. The low frequency remainder at
the current time tends to zero by the same series estimate.
Thus \eqref{eq:heatgradient} and \eqref{eq:upgraded} are unchanged.
For the test at $\mu$, take $\mu$ dyadic. The radii between $\mu$
and one cost $C\mu(1+|\log\mu|)+o(1)$ by the interior gradient
bound, with the error tending to zero for fixed $\mu$.
The larger radii cost $C\mu+o(1)$ by enlarging each shifted ball
one dyadic step and estimating the new mean locally.
Since $\gamma<1$, this still proves \eqref{eq:excess}.
Enlargement by a fixed factor also suffices for tests at nearby
endpoints. The argument of Corollary~\ref{cor:oscchart} consequently
gives a left chart if
\begin{equation}\label{eq:sumchart}
 \sup_{-1<s<0}\sum_{j\ge0}2^{-j}\sup_{B_{2^j}}|f(s)|\le c_0
\end{equation}
for small enough $c_0>0$. Indeed this bound makes the local
suprema and all exterior differences used in the pair energy
estimate small.

\subsection{Propagation of a radial majorant}
We prove Theorem~\ref{thm:first}. Fix $0<\rho<\beta$ and put
\[
       h_j=\sum_{i\ge0}2^{-\rho|i-j|}b_i .
\]
Then $h_{j+1}/h_j$ lies between $2^{-\rho}$ and $2^\rho$ when
$\mathcal A>0$, and
\begin{equation}\label{eq:smoothsequence}
   \sum h_j+\sup_j(1+j)h_j\le C_\rho\mathcal A .
\end{equation}
If all $b_j=0$ the scalar at the initial time is constant and
the assertion follows by uniqueness. Write $P(y)=\sqrt{1+|y|^2}$.
There is a smooth positive function $H$ with
\[
 H(y)>|f(-3/2,y)|,\quad H(y)\asymp 2^j h_j
    \quad(2^j\le P(y)<2^{j+1}),\qquad
 |\nabla H(y)|\le C H(y)/P(y).
\]
Indeed, interpolate the sequence $2^j h_j$ by a smooth partition
of unity in $\log_2 P$ with supports of length at most four and
multiply by a sufficiently large fixed constant. Adjacent ratios
are controlled and $b_{j+1}\le 2^\rho h_j$.
This construction gives $H(y)\to\infty$ at infinity and
\[
 H(z)\le C H(y)\max\{1,(P(z)/P(y))^{1+\rho}\}.
\]

Let $Q(s,y)=e^{A(s+3/2)}H(y)$ with $A>0$ fixed below.
Assume $e^{3A/2}\mathcal A\le\epsilon$ for a small constant
$\epsilon$. At a first contact of $|f|$ with $Q$ before zero,
write $g=f$ or $g=-f$ so that $g(y)=Q(s,y)=Q$, and put
$P=P(y)$. Contact occurs at a finite point since $f$ is bounded
at the fixed scale. We have $\nabla g(y)=\nabla Q(s,y)$.
For $|z|\le1$,
$g(y+z)-g(y)\le C Q|z|/P$. With
\[
       D=\int_{|z|\le1}|g(y+z)-g(y)|\,|z|^{-2-\beta}\dd z ,
\]
we obtain
\begin{equation}\label{eq:touchdiff}
      \Lambda^\beta g(y)-\int\phi\Lambda^\beta g\ge cD-CQ .
\end{equation}
Indeed the negative part of the signed local difference costs
$C Q/P$ since $\beta<1$. For the input in $B_{4P}$ outside the
unit ball about $y$ use $|g|\le C Q$ and integrability of the
kernel there. Its averaged contribution costs at most $C Q$
by $\Lambda^\beta\phi\in L^1$. For the remaining input the
difference of kernels costs $C P|z|^{-3-\beta}$, integrable
against $C Q(|z|/P)^{1+\rho}$ with total at most $C Q P^{-\beta}$
because $\rho<\beta$.

For the velocity one has
\begin{equation}\label{eq:touchv}
 |v(y)|\le CD+C\epsilon P,\qquad \|v\|_{L^2(B_1)}\le C\epsilon .
\end{equation}
In the unit ball at $y$ subtract $f(y)$ against the odd kernel
and use $D$. The rest of the input in $B_{4P}$ costs at most
$C Q(1+\log P)$, including its averaged transform since
$|\RR^*\phi(z)|\le C(1+|z|)^{-2}$ componentwise. This is
$O(\epsilon P)$ by the supremum in \eqref{eq:smoothsequence}.
The exterior difference costs
$C P\sum_i e^{3A/2}h_i\le C\epsilon P$. The $L^2$ assertion follows
by splitting at radius four and applying the local Riesz bound.
When the sign is reversed, $v$ remains the drift of $f$.

The normalized equation for $g$ reads
\[
 g_s+v\cdot\nabla g+\Lambda^\beta g
                 =\int\phi(v\cdot\nabla g+\Lambda^\beta g).
\]
The mean transport costs $C\epsilon Q$ by integration by parts
and \eqref{eq:touchv}. Since $Q/P\le C\epsilon$,
\eqref{eq:touchdiff}--\eqref{eq:touchv} imply at contact
\[
       g_s\le -(c-C\epsilon)D+C(1+\epsilon)Q .
\]
Choose $\epsilon$ sufficiently small, then $A$ larger than the
coefficient of $Q$. This contradicts $g_s\ge A Q$. Reducing
$\epsilon$ if necessary, the resulting majorant gives
\eqref{eq:sumchart} by \eqref{eq:smoothsequence}. Thus
$\mathcal A$ has the required lower bound at any left singular
point.

\subsection{The physical ball}
Set $N=\log(e/r)$. Take $J$ the least integer with
$2^J\ge K r^{-a}N$, with $K$ a sufficiently large fixed constant.
Since $|f|\le2M r^{-a}$, the terms $j>J$ in both parts of
\eqref{eq:pointnorm} contribute at most $C_\beta M/K$ for all
sufficiently small $r$ at fixed $K$. For $j\le J$, comparison with
the smooth mean gives
\[
 b_j\le C r^\beta
       \|\nabla\theta(t)\|_{L^\infty(B_{2^Jr}(X_r(t)))} .
\]
There are at most $C_\beta N$ such terms, and $2^Jr\le2Kr^\beta N$.
Finally \eqref{eq:velmean} gives $|X_r(t)-x_*|\le C_M\tau N$.
This proves \eqref{eq:gradient} for viscosity one. Apply the
time and amplitude rescaling at the beginning of
Section~\ref{sec:chart} for general $\nu$.

If a smooth periodic trajectory has a positive finite maximal
smooth lifetime, at least one left singular point must exist.
Otherwise a finite cover and Proposition~\ref{prop:classical}
give uniform bounds at every spatial order near the final time.
The equation then gives a smooth limiting datum and local smooth
existence extends the trajectory. This argument does not select
a singular point or establish that such a trajectory exists.

\section{The real-space theorem and its formal proof}\label{sec:lifts}

A version of the dimension theorem uses only one entropy power
and allows infinite total energy. We give its precise hypotheses,
explain the relation with \eqref{eq:sqg}, and describe the
independent proof in Lean~4.

\subsection{A formulation with one translated entropy}
Put $q=4/(2-\beta)$ and let $I$ be an open interval. All spatial
variables in this section range over the plane. Let $\theta,u$ be
jointly measurable, and $b(t)$ a measurable vector. On each compact
subinterval suppose that $\theta$ and $b$ are essentially bounded
and that $\D_\infty$ from \eqref{eq:density} is integrable on the
product of that subinterval with each bounded spatial ball.
Define
\[
 K(h)=\frac{(h_2,-h_1)}{2\pi |h|^3},\qquad
 K_0=K\mathbf1_{\{|h|<1\}},\qquad K_1=K-K_0 .
\]
Require the following representation almost everywhere, with
absolutely convergent integrals,
\begin{align}
 u(t,x)&=b(t)+N(t,x)+F(t,x), \label{eq:graph}\\
 N(t,x)&=\int_{\R^2} K_0(x-y)(\theta(t,y)-\theta(t,x))\dd y,\nonumber\\
 F(t,x)&=\int_{\R^2}(K_1(x-y)-K_1(-y))\theta(t,y)\dd y .\nonumber
\end{align}
The vector $b$ fixes the spatial constant in the velocity.
The divergence of $u$ vanishes in distributions. For
$\psi\in C_c^\infty(I\times\R^2)$ write
\begin{align*}
 \mathcal L(G,\psi)&=\iint G(\theta)
               (\partial_t\psi+u\cdot\nabla\psi)\dd x\dd t,\\
 \mathcal E(H,\psi)&=
 \iiint\frac{\delta_h\theta\,\delta_h(\psi H(\theta))}
                  {|h|^{2+\beta}}\dd h\dd x\dd t ,
\end{align*}
where $\delta_h f(x)=f(x+h)-f(x)$.
With $\alpha>0$ require
\begin{align*}
 \mathcal L(\mathrm{id},\psi)&=(\alpha/2)\mathcal E(1,\psi),\\
 \mathcal L(G_m,\psi)&\ge(\alpha/2)\mathcal E(G_m',\psi)
           \quad(m\in\R,\ \psi\ge0),\qquad G_m(v)=|v-m|^q .
\end{align*}
All test integrals, including those for the divergence, must
converge absolutely. We call $(\theta,u)$ a suitable lift if these
requirements hold for some $b$. The normalization for \eqref{eq:sqg}
is $\alpha=\nu c_\beta$.

Let $S$ consist of points of $I\times\R^2$ which have no cylindrical
neighborhood with a measurable representative of $\theta$ uniformly
$C^\gamma$ in space for some $1-\beta<\gamma<1$. Equality of the
representative with $\theta$ is required almost everywhere on that
neighborhood. Its spatial seminorm bound holds at every time there.

\begin{thm}\label{thm:lift}
For every suitable lift with $2/3\le\beta<1$ and $\alpha>0$ all
three assertions of Theorem~\ref{thm:main} hold with $\Sigma=S$.
More precisely, for every compact $E\subset I\times\R^2$,
\[
 N_r(S\cap E)\,r^{5-3\beta}=o\bigl(\log(e/r)^{3\beta-2}\bigr).
\]
For each $4-3\beta<s\le2$, the times when $S_t$ fails to have
locally zero upper $s$-dimensional Minkowski content form a set
of zero $\HH^{(4-2\beta-s)/\beta}$ measure.
\end{thm}

\subsection{Identification of the velocity}
Every solution of Definition~\ref{def:suitable}, lifted periodically
when necessary, meets these hypotheses. To check the singular
integral, use $K=J\nabla(1/(2\pi |h|))$. The heat kernel formula
\[
 \frac1{2\pi |h|}=\int_0^\infty
            \frac{e^{-|h|^2/(4s)}}{4\pi s}\,\frac{\dd s}{\sqrt{\pi s}}
\]
gives the angular frequency multiplier $iJ\xi/|\xi|$ after
differentiation. The distributional derivative here is the
principal value, since the constant part of the boundary test
integrates to zero on each small circle.
By Cauchy--Schwarz the absolute near integral is bounded by
\[
 C\D_\infty(t,x)^{1/2}
         \left(\int_{|h|<1}|h|^{-2+\beta}\dd h\right)^{1/2}.
\]
The far difference is integrable against bounded data since for
$|y|>2(1+|x|)$ it is $O(|x||y|^{-3})$. On the plane put
$b(t)=\int K_1(-y)\theta(t,y)\dd y$. This is bounded on each
slab since $K_1\in L^2$. The near estimate and the $L^2$ tail
bound give \eqref{eq:graph} by approximation in $H^{\beta/2}$.

On the periodic lift let $Q$ be a period cell and take
$b(t)=-\fint_Q F(t,x)\dd x$. This is measurable and bounded on
the slab. The near term has zero cell average by translation.
For a mode $e^{ik\cdot x}$, truncate the two far terms at
$|x-y|<A$ and $|y|<A$, respectively. The error relative to a
common truncation is $O(|x|/A)$ for bounded $x$. For $k\ne0$,
integration by parts in the direction $k/|k|$ bounds the
oscillatory tail by $C/(A|k|)$. Thus the nonconstant part has
multiplier $iJk/|k|$. The remaining constant cancels on subtracting
the cell average, and the constant mode contributes zero by oddness.
Approximation by Fourier polynomials in $H^{\beta/2}(Q)$ gives
\eqref{eq:graph}. The near integrals converge locally in $L^2$.
For the far difference, sum the tail bound over translated cells
and use the cell $L^1$ norm of the error. This gives locally uniform
convergence without integrating either far kernel separately at
infinity.

For the weak and entropy pairings, the near part is absolutely
integrable by Cauchy--Schwarz, using the local energy and the
Lipschitz bound for $G'_m$ on the scalar range. The far part uses
the compact support of at least one test factor and integrability
of $|h|^{-2-\beta}$ at infinity. Local $L^2$ of $u$ suffices for
the fluxes. On a periodic lift one can therefore periodize the
test and unfold each integral.

The identified representative gives the same failure set. Indeed,
on a smaller spatial ball the common H\"older bound and the scalar
bound yield compactness in the uniform norm along good times
approaching any exceptional time. Weak $L^2$ continuity identifies
every limit, giving the same estimate at all times for the
representative of Definition~\ref{def:suitable}. Conversely that
representative on a smaller cylinder supplies the local witness.
The product maximum metric used for the covers in Lean and the
Euclidean metric give equivalent estimates by comparison of balls.
For the torus, cover the preimage over a closed period square and
project. The projection is Lipschitz, and the projection of the
spatial neighborhood of the lifted section in that square covers
the corresponding neighborhood downstairs. Splitting into cells
shows that projection cannot increase area.

\subsection{Proof of Theorem~\ref{thm:lift}}
The accompanying Lean~4 proof establishes the theorem directly
for the laws above. Here is the argument and a guide to its
main steps. The formalization uses a smooth radial truncation
$K_r$ of the far part of the kernel. Its coarse velocity is
\[
 B_r(t,x)=b(t)+\int (K_r(x-y)-K_1(-y))\theta(t,y)\dd y .
\]
The omitted near kernel is odd. The field $B_r$ has zero
divergence and bounded spatial derivatives on the compact regions
in use. To obtain area control at a single earlier time one
approximates trajectories by compositions of Euler steps with
time-integrated velocity. On a time step of length $h$ the
linear contribution to the Jacobian determinant vanishes by
incompressibility. The error is $O_r(h^2)$, so the loss of
area tends to zero. The endpoint estimate passes to the exact
paths by outer regularity. This proof needs no jointly measurable
selection of paths on the set of bad anchors.

For a normalized field $f$ and a spatial cutoff $\chi_L$, use the
minimum of $\int\chi_L|f-m|^q$ over constants $m$. Its minimizer
annihilates the integral of the first derivative with respect to
$m$. Translated entropy inequalities at fixed levels give the
increment estimate for the minimum, using time partitions and
a common set of Lebesgue times in local $L^1$. This avoids taking
a time derivative of the minimizing constant. The inequalities
of Section~\ref{sec:slice} have counterparts coupling each
localized dissipation to that at four times the radius. The
latter coefficient can be absorbed uniformly. At the largest
two radii one uses the integrated square-increment density on a
fixed enlargement of the slab. The inequalities $q\ge3$ and
$2/q\le\beta$ allow this step at $\beta=2/3$.

In the improvement step the formal proof uses an interior bound
for spatial differences of the mollified field. The weak equation
supplies continuous time representatives for these differences.
A localized maximum argument uses the sign of the near diffusion
and the decay of the difference of two far kernels. This yields
the estimate on the regular part needed in the entropy improvement,
with constants independent of the particular field. Iteration
with $\gamma=1/2$ and $\sigma=3/4$ gives Campanato bounds.
A countable family of balls gives a common full set of times
before the H\"older representative is reconstructed.
These estimates replace the compactness argument of
Section~\ref{sec:chart} in the formal proof.

The resulting earlier-time criterion is applied with
$\xi=\beta/2$ and $b_1=1/(2q)$. As in Section~\ref{sec:dimension},
failed tests are charged to the truncated dissipation. For local
speed control one can use $\D_\infty$ of the scalar itself,
since $B_r-B_{2r}$ has a smooth annular kernel of mean zero.
Its time oscillation follows by testing the weak equation with
this kernel. The covering argument then gives the desired bounds.
For example, to see the precise logarithmic power, use
\eqref{eq:volume} with radius $\rho=c r/\log(e/r)$.
A disjoint packing gives $N_{2\rho}\rho^3=o(r^{3\beta-2})$.
Since $\log(e/\rho)\sim\log(e/r)$ and $r\mapsto\rho$ covers an
interval at zero, this is the stated limit through all radii.

The proof terms in the namespace \code{PartialSQG} are
\code{moving\_cylinders}, \code{dissipative\_sqg},
\code{covering\_count} and \code{exceptional\_times}. They use
the same real-space definitions as the independent comparison
statements. The first allows arbitrary $\alpha>0$ and the second
inserts the integral defining $c_\beta$, including its positivity.
The last two give the quantitative refinements.
\hfill$\square$

\section*{Authorship and verification}
Jianuo Xu set the research problem and selected the results for
this article. The mathematical arguments, manuscript and Lean
formalization were developed primarily by OpenAI Codex, including
parallel searches, proof development, checks and revisions.
No independent human verification is claimed.
Theorem~\ref{thm:lift} has a Lean~4.37.1 proof with Mathlib.
The Fourier identification, passage to the quotient, construction
of suitable solutions, local classical regularity and the additional
arguments in Sections~\ref{sec:smoothing}, \ref{sec:intrinsic}
and~\ref{sec:first} are analytical. In particular the logarithmic
Hausdorff gauge and the first-singularity estimate are outside the
formal theorem.

\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiref}[2]{\href{https://doi.org/#1}{#2}}


\begin{thebibliography}{99}

\bibitem{AB}
Z.~Akridge and Z.~Bradshaw,
\emph{Regularity, uniqueness and the relative size of small and large scales in SQG flows},
\doiref{10.1007/s00021-025-00947-x}{J. Math. Fluid Mech. \textbf{27} (2025), article 51}.
Numbering from \arxivref{2411.15040v1}.

\bibitem{BCD}
H.~Bahouri, J.-Y.~Chemin and R.~Danchin,
\emph{Fourier Analysis and Nonlinear Partial Differential Equations},
\doiref{10.1007/978-3-642-16830-7}{Grundlehren der mathematischen Wissenschaften \textbf{343}, Springer, 2011}.

\bibitem{CS}
L.~Caffarelli and L.~Silvestre,
\emph{An extension problem related to the fractional Laplacian},
\doiref{10.1080/03605300600987306}{Comm. Partial Differential Equations \textbf{32} (2007), 1245--1260}.
\arxivref{math/0608640}.

\bibitem{CV}
L.~Caffarelli and A.~Vasseur,
\emph{Drift diffusion equations with fractional diffusion and the quasi-geostrophic equation},
\doiref{10.4007/annals.2010.171.1903}{Ann. of Math. (2) \textbf{171} (2010), 1903--1930}.
\arxivref{math/0608447}.

\bibitem{CH1}
M.~Colombo and S.~Haffter,
\emph{Estimate on the dimension of the singular set of the supercritical surface quasigeostrophic equation},
\doiref{10.1007/s40818-021-00093-3}{Ann. PDE \textbf{7} (2021), article 6}.
\arxivref{2012.12006v1}.

\bibitem{CH2}
M.~Colombo and S.~Haffter,
\emph{Improved Hausdorff dimension estimate of the singular set of the supercritical surface quasigeostrophic equation},
\arxivref{2202.12190v1} (2022).

\bibitem{CMT}
P.~Constantin, A.~J.~Majda and E.~Tabak,
\emph{Formation of strong fronts in the 2-D quasigeostrophic thermal active scalar},
\href{https://math.nyu.edu/~tabak/publications/bigQG.pdf}{Nonlinearity \textbf{7} (1994), 1495--1533}.

\bibitem{CW}
P.~Constantin and J.~Wu,
\emph{Regularity of H\"older continuous solutions of the supercritical quasi-geostrophic equation},
\doiref{10.1016/j.anihpc.2007.10.001}{Ann. Inst. H. Poincar\'e C Anal. Non Lin\'eaire \textbf{25} (2008), 1103--1110}.
\arxivref{math/0701592}.

\bibitem{DKV}
M.~Dabkowski, A.~Kiselev and V.~Vicol,
\emph{Global well-posedness for a slightly supercritical surface quasi-geostrophic equation},
\doiref{10.1088/0951-7715/25/5/1525}{Nonlinearity \textbf{25} (2012), 1525--1535}.
\arxivref{1106.2137v2}.

\bibitem{DPV}
E.~Di Nezza, G.~Palatucci and E.~Valdinoci,
\emph{Hitchhiker's guide to the fractional Sobolev spaces},
\doiref{10.1016/j.bulsci.2011.12.004}{Bull. Sci. Math. \textbf{136} (2012), 521--573}.
\arxivref{1104.4345}.

\bibitem{KNV}
A.~Kiselev, F.~Nazarov and A.~Volberg,
\emph{Global well-posedness for the critical 2D dissipative quasi-geostrophic equation},
\doiref{10.1007/s00222-006-0020-3}{Invent. Math. \textbf{167} (2007), 445--453}.
\arxivref{math/0604185v1}.

\bibitem{Simon}
J.~Simon, \emph{Compact sets in the space $L^p(0,T;B)$},
\doiref{10.1007/BF01762360}{Ann. Mat. Pura Appl. (4) \textbf{146}, 65--96}.

\bibitem{XuTS}
J.~Xu, \emph{Terminal spectra and large global solutions for
supercritical dissipative SQG},
\href{https://hexagonmath.org/2612.08256v1}{Hexagon 2612.08256v1} (2026).
\href{https://github.com/x-jn/sqg-supercritical-dissipation/tree/c0d99d1127650eec94ca9fc2b76b7f619a71038e}{Lean formalization, revision \texttt{c0d99d1}}.

\bibitem{ZL}
H.~Zhang and J.~Li,
\emph{Global large, smooth solutions of the 2D surface quasi-geostrophic equations},
\doiref{10.1002/mma.7392}{Math. Methods Appl. Sci. \textbf{44} (2021), 10076--10083}.
\arxivref{1911.08210v3}.

\end{thebibliography}
\end{document}